\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{array,booktabs,longtable}
\usepackage{textcomp}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}
\usepackage{needspace}
\begin{document}
\begin{center}
{\small\scshape DPIT (Dimensional Perception--Inference Theory) \ensuremath{\cdot} Note \ensuremath{\cdot} 4 January 2027 \ensuremath{\cdot} Version 2.4}\\[0.8em]
{\LARGE\bfseries How the Tensor Step Reaches Langlands Reciprocity: A Readable Map}\\[0.8em]
{\normalsize\itshape One kind of argument, proved three times beneath both directions of reciprocity in the anonymous Lean release constantterm/gln; its exact forms follow from one posted theorem, and the crossing breaks between thin-square widths \ensuremath{\delta} = 0.094 and \ensuremath{\delta} = 8/47 (exact span): 1/5 is exact for families without cancellation, and cancelling families built from the eight-square and Hurwitz--Radon identities go below it, with every new step checkable by hand}\\[1em]
{\small Ajay Andrews \ensuremath{\cdot} Carbon AI Labs (independent researcher), India \ensuremath{\cdot} ORCID 0009-0005-6387-8894\\ doi:10.5281/zenodo.25939418 (version 2.4) \ensuremath{\cdot} all versions doi:10.5281/zenodo.25884936}
\end{center}
 
\begin{quote}

\textbf{New in version 2.} (1) The exact-span form of B, and C, follow from one theorem: Theorem 1.2 of OpenAI's paper of 24 November 2026 (posted, not refereed), by Strassen's method from the 1980s. The same theorem gives an A-type functional (a spectral point with non-tree wire prices) over every field; whether it is a functional in the repository's own sense has not been checked. (2) The repository's proofs of B and C belong to the same family of methods as that paper, but use different statements. (3) For the approximate form of B we show, with elementary pen-and-paper arguments (one of them a Siegel-lemma pigeonhole), that the approximation adds at most about 2r/C directions to the span of r thin squares, and we reformulate the rest as one open step (R2\ensuremath{'}). (4) One candidate route, a uniform precision gap, is false, with an explicit counterexample. Every new step is written out in appendix B so that a mathematician can check it by hand, without Lean. The steps were found and written by AI under the author's direction and have not been refereed. 

\textbf{Version 2.1} (3 January 2027) adds a credit we had missed: \href{https://github.com/leenathomas01/gln-proof-forensics/blob/main/docs/findings.md}{gln-proof-forensics} (29 December 2026) first reported that B is used by 26 of the 29 \texttt{Results} theorems, including \texttt{galois\_\allowbreak{}to\_\allowbreak{}automorphic}. It also narrows the PDF subtitle to match the text. No result changed. 

\textbf{Version 2.2} (3 January 2027) corrects our account of prior work. (1) B's approximate form is already linked to OpenAI's flats in both directions by Lean proofs that others posted before our version 2: \href{https://github.com/artuskg/serious-integers-public/tree/main/bridges/2026-12-31-four-lean-bridges}{artuskg/\allowbreak{}serious-integers-public} proves "OpenAI's Euclidean 2-flat over \ensuremath{\mathbb{Q}} implies gln's \texttt{Seed.\allowbreak{}Claim}" (31 December 2026) and the converse (2 January 2027). These proofs are AI-written and kernel-checked by their authors; we did not rerun them. So R2\ensuremath{'} is no longer an open step for B's approximate form. It stays open only as the last step of our own pen-and-paper route (appendix B). (2) J. Washburn (16 December 2026) showed that OpenAI's and Alp\"oge's formal libraries rest on one root statement, with a proof checkable by hand. (3) A first appeared as step 1 of the Alp\"oge et al. release of 7 December 2026, not first in gln. (4) The \href{https://github.com/Archolith/gln-proof-atlas/issues/1}{GLN Proof Atlas} independently reproduced our six shortest routes and three dependent counts, and all 83 steps of our witness paths; we add how many of the 29 \texttt{Results} theorems use each statement, and state our counting convention. (5) \href{https://github.com/aimathpapers/gln-crossing-equivalence}{aimathpapers/\allowbreak{}gln-crossing-equivalence} (31 December 2026) posted a Lean proof that gln's \texttt{Seed.\allowbreak{}Claim} is equivalent to \texttt{NoRingIdentity} (Alp\"oge's dyadic cycle bound) and to T. Eto's \texttt{NoModOrder}, by a rounding argument that avoids R2\ensuremath{'}. (6) Across scales: a family that near-spans X can have no clean smaller frame (appendix B7, B8). (7) We add two observations on what a quantum observer sees (point 5 of "What A, B and C follow from"): local and non-crossing quantum functionals cannot detect the crossing, and with continuous coefficients the approximate form needs no step like R2\ensuremath{'}. (8) \textbf{New result: where the crossing breaks.} gln proves that X cannot be built from 2\textsuperscript{\ensuremath{\delta}k} thin squares for some \ensuremath{\delta}, but gives no value. We give explicit bounds for the exact span: no family exists at any size k \ensuremath{\ge} 1 when \ensuremath{\delta} \textless{} (\ensuremath{\surd}2 \ensuremath{-} 1)/(3 + \ensuremath{\surd}2) \ensuremath{\approx} 0.094; a family of 2\textsuperscript{k/5} thin squares suffices at \ensuremath{\delta} = 1/5 (a single square needs \ensuremath{\delta} \ensuremath{\ge} 1/4); and the transition has no gaps across sizes (a family at one size gives families at all large sizes for every larger \ensuremath{\delta}). So the breaking point lies between 0.094 and 1/5 (point 6, appendix B10). As far as we found, this window is not stated elsewhere; artuskg's Lean proof (point 4) implicitly fixes \ensuremath{\delta} = 1/512 for B's approximate form. No earlier result of ours changed; our claims about what is open and what is first are narrowed. 

\textbf{Version 2.3} (4 January 2027) adds three results on what going below \ensuremath{\delta} = 1/5 requires (point 7, appendix B11). (1) \textbf{Without cancellation, 1/5 is exact.} When \ensuremath{\delta} \textless{} 1/5, no family of at most 2\textsuperscript{\ensuremath{\delta}k} thin squares has X as a nonnegative combination, at any size k \ensuremath{\ge} 1 and whatever the lean \ensuremath{\theta} of each square; the slicing family of point 6 attains 1/5. So the breaking point can lie below 1/5 only through cancellation. (2) Even with cancellation, a family whose members all lean the same way (one \ensuremath{\theta}) needs \ensuremath{\delta} \ensuremath{\ge} 1/5. (3) The pieces of OpenAI's crossing identity, a natural source of cancellation, do not fit one per thin square when the intermediate state is carried on the bonds as mode occupations: that needs \ensuremath{\delta} \ensuremath{\ge} \ensuremath{\surd}2/6 \ensuremath{\approx} 0.236 for every fixed split of the modes (asymptotically). The window 0.094 \ensuremath{\le} \ensuremath{\delta}* \ensuremath{\le} 1/5 is unchanged. As far as we found, none of the three is stated elsewhere; (1) and (2) are short counting arguments, and the entropy form of (1) uses the information bound behind the common-information bounds for nonnegative rank. No earlier result changed. 

\textbf{Version 2.4} (4 January 2027) answers the question that version 2.3 left open: \textbf{cancellation does go below 1/5} (point 8, appendix B12). Families of thin squares built from signed-permutation identities have X as an exact rational combination at \ensuremath{\delta} = 13/66 \ensuremath{\approx} 0.197 (eight-square identity, k = 66, 2\textsuperscript{13} squares) and at \ensuremath{\delta} = 131/752 \ensuremath{\approx} 0.174 (Hurwitz--Radon formula [16, 128, 128], k = 752, 2\textsuperscript{129} squares), and a short rounding proof gives \ensuremath{\delta}* \ensuremath{\le} 8/47 \ensuremath{\approx} 0.170 (a bound on the infimum; no family is claimed at 8/47 itself). The window for the exact span is now 0.094 \ensuremath{\le} \ensuremath{\delta}* \ensuremath{\le} 131/752 by exact computer checks, and \ensuremath{\le} 8/47 by the proof; the values are not claimed optimal. The identities are classical (Degen, Graves, Hurwitz, Radon), and their use block by block is from Anthropic's 3-SAT paper; placing their pieces in gln's thin squares, the families and the bounds were not found in what we checked. Two fresh-session AI reviewers redid the checks with their own code and found that the claims hold; their fixes are applied. Version 2.3 pointed to OpenAI's asymptotic crossing identity as the candidate; the finite identities, which appear in the Anthropic paper that identity is credited to, were the simpler route, and we should have tried them first. No earlier result changed; the statements of version 2.3 that the question was open are updated. 

\textbf{How this note was made.} The author shared handwritten notes and ideas with an AI assistant (Claude, Anthropic) as context. The assistant turned some of these ideas into precise questions, designed and ran the tests, wrote out the proofs and drafted the text; the author chose which directions to pursue and what to publish. For example, the question of how squares could cancel one another led to points 7 and 8. We describe this because it shows one way to use AI as a research tool: each new step is written out so that a reader can follow and check it by hand. Formal proofs in Lean, such as those of the repository mapped here, give the strong guarantee of a machine check, but can be hard to follow without Lean; this note aims to complement them with arguments a reader can follow. \end{quote}
 
\section*{In plain words}

On 29 December 2026 an anonymous account published \href{https://github.com/constantterm/gln}{constantterm/\allowbreak{}gln}, about 18 million lines of Lean code claiming Langlands reciprocity for GL\textsubscript{n}. Computers can check that the steps follow. They don't tell a reader what the proof rests on, or why. 

This note maps one part of it. \textbf{The proofs of both directions of reciprocity rest on one kind of argument, which the repository proves three times.} The argument is about four points on a square: 
\begin{quote}

Joining the opposite corners of a square is expensive. It can't be put together cheaply from pieces that only use the sides. \end{quote}

Each of the three versions does a different job: 

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.094\linewidth}>{\raggedright\arraybackslash}p{0.503\linewidth}>{\raggedright\arraybackslash}p{0.348\linewidth}}
\toprule
 & \textbf{What is proved} & \textbf{What it is used for} \\
\midrule
\textbf{A} & There is a way to measure distance in which the two diagonals together cost more than either pair of opposite sides & Counting prime numbers \\
\textbf{B} & The "crossing" pattern can't be built from a few thin squares & Building the Langlands group \\
\textbf{C} & The same as B, in arithmetic modulo a prime p & The Riemann hypothesis for varieties over finite fields \\
\bottomrule
\end{tabular}
\end{center}

All three are proved by contradiction with a diagonal argument: if the opposite were true, more could be compressed than is possible. 
\section*{For mathematicians}

Commit \href{https://github.com/constantterm/gln/tree/9924a353b78b2920c20fdf585ae0e302d6206451}{\texttt{9924a35}}. Every step below is listed with file and line in appendix A. 

\textbf{The three statements} 
\begin{itemize}
 \item \textbf{A.} \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/AbcAndZeta/NonTreeFunctional/Main.lean\#L29}{\texttt{PlaneNet.\allowbreak{}hasNonTreeFunctional}}: over any normed domain O there is a functional F on tensors with four legs such that max(d(0,1) + d(2,3), d(0,3) + d(1,2)) \textless{} d(0,2) + d(1,3). In a tree metric, the two largest of the three sums are always equal. Here one is strictly largest, so these distances don't come from a tree.
 \item \textbf{B.} \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Foundations/PlanarCrossing/Main.lean\#L17}{\texttt{GaussianFoundations.\allowbreak{}Seed.\allowbreak{}claim}}: let X(x) = 1 if x\ensuremath{{}_0} = x\ensuremath{{}_2} and x\ensuremath{{}_1} = x\ensuremath{{}_3}, and 0 otherwise, on an alphabet of size 2\textsuperscript{k}. It is false that, for every \ensuremath{\delta} \textgreater{} 0 and C, and all large k, X lies in the span of arrays within 2\textsuperscript{\ensuremath{-}Ck} (in the sense of \texttt{nearSpan}) of a family of at most 2\textsuperscript{\ensuremath{\delta}k} thin squares. A thin square may have wide sides, but its diagonals carry at most 2\textsuperscript{\ensuremath{\delta}k}.
 \item \textbf{C.} \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Ramanujan/HardFields/WireCrossingDiagonalArgument/Main.lean\#L79}{\texttt{RamanujanBound.\allowbreak{}HardFields.\allowbreak{}not\_\allowbreak{}crossingBuilt}}: for every prime p, the same failure for exact spans over \ensuremath{\mathbb{F}}\textsubscript{p}.
 \end{itemize}

In A the four points are the legs of a tensor, and in B and C they are the corners of the array. In each case the pairs 0--2 and 1--3 are the diagonals. 

\textbf{How each one travels up} 
\begin{itemize}
 \item \textbf{A \ensuremath{\to} counting primes.} The functional can be chosen to obey a Liouville-type inequality (\texttt{Tensor.\allowbreak{}exists\_\allowbreak{}obeysLiouville}). That gives a rank on matrices over a number field with a product-formula bound over the primes, and then an adelic model (\texttt{AdelicModel.\allowbreak{}nonempty}). The model is used to get the density of primes with a given Frobenius (\texttt{hasDensity\_\allowbreak{}law}), and from there the Sato--Tate statements inside the reciprocity theorems.
 \item \textbf{B \ensuremath{\to} the Langlands group.} The failure of cheap crossing gives the first "charged bit models" (\texttt{FirstChargedBitModelsExist}), which the repository's base objects are built on. One route leads to Frobenius elements for covers (\texttt{LanglandsGroupTheory.\allowbreak{}exists\_\allowbreak{}frobenius}), another to the existence of the Langlands group (\texttt{GeneralLinearForms.\allowbreak{}Langlands.\allowbreak{}langlandsGroup}).
 \item \textbf{C \ensuremath{\to} Weil's Riemann hypothesis.} For each p it gives a "hard" coefficient field of characteristic p (\texttt{RamanujanBound.\allowbreak{}exists\_\allowbreak{}isHard}). The repository's cohomology over such fields proves the Riemann hypothesis for varieties over finite fields (\texttt{GaussianCohomology.\allowbreak{}Weil.\allowbreak{}riemannHypothesis}), which is then used to show that the representations attached to varieties are algebraic (\texttt{varietiesAreAlgebraic}).
 \end{itemize}

\textbf{Where they meet.} \texttt{Results.\allowbreak{}galois\_\allowbreak{}to\_\allowbreak{}automorphic} and \texttt{Results.\allowbreak{}automorphic\_\allowbreak{}to\_\allowbreak{}galois} each bundle several statements. We checked the theorems that prove those parts, and every one of them depends on A, B and C. Some of these theorems prove several parts at once, so this is not a claim about each smallest clause. For B, the use by the \texttt{Results} theorems was first reported by \href{https://github.com/leenathomas01/gln-proof-forensics/blob/main/docs/findings.md}{gln-proof-forensics} (29 December 2026: 26 of the 29 \texttt{Results} theorems); what this map adds is A and C, both directions of reciprocity, and the shortest routes. 

Shortest routes, in steps: 

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.392\linewidth}>{\raggedright\arraybackslash}p{0.180\linewidth}>{\raggedright\arraybackslash}p{0.180\linewidth}>{\raggedright\arraybackslash}p{0.180\linewidth}}
\toprule
 & \textbf{A} & \textbf{B} & \textbf{C} \\
\midrule
Galois \ensuremath{\to} automorphic & 19 & 10 & 15 \\
Automorphic \ensuremath{\to} Galois & 17 & 9 & 13 \\
\bottomrule
\end{tabular}
\end{center}
 
\section*{What A, B and C follow from (new in version 2)}

\textbf{In plain words.} The three versions of the square argument are not three separate ideas. The exact form of B, and C, follow from one theorem in OpenAI's paper of 24 November 2026 (not refereed), by a standard method from the 1980s, and the same theorem gives a functional of A's type in every characteristic. The repository proves them separately, and it proves B and C with the same kind of machinery as OpenAI's paper, but with different statements. The approximate form of B also follows from OpenAI's flats, by Lean proofs that others posted (credited in point 4); our pen-and-paper route to it stops one step short. 

\textbf{1. From a non-tree functional to exact-span B, by Strassen's method.} A Strassen spectral point cannot increase under local maps, adds up over direct sums and multiplies over tensor products (see Christandl, Vrana and Zuiddam, arXiv:1709.07851). Under such a functional the crossing array X of size 2\textsuperscript{k} (two perfect channels, one on each diagonal) costs 2\textsuperscript{k(d(0,2)+d(1,3))}. A thin square is a restriction of wires on its six edges, so it costs at most 2\textsuperscript{k\ensuremath{\cdot}max(d(0,1)+d(2,3), d(0,3)+d(1,2)) + O(\ensuremath{\delta}k)}, and a combination of 2\textsuperscript{\ensuremath{\delta}k} of them is a restriction of their direct sum, which adds only a factor 2\textsuperscript{\ensuremath{\delta}k}. So a spectral point with A's strict inequality rules out writing X as an exact combination of few thin squares (appendix B1). For the repository's own functional the sum bound \texttt{apply\_\allowbreak{}sum\_\allowbreak{}le} (\texttt{Tensor/\allowbreak{}Functional.\allowbreak{}lean:196}) plays the role of additivity; we have not written that version out. The repository's own framework contains these steps (\texttt{Tensor/\allowbreak{}Sums.\allowbreak{}lean:47}, \texttt{Tensor/\allowbreak{}Functional.\allowbreak{}lean:163}; its folder is \texttt{ForMathlib/\allowbreak{}AsymptoticSpectrum}). 

\textbf{2. OpenAI's Theorem 1.2 gives A-type functionals in every characteristic.} The repository proves A for normed domains, which it requires to have characteristic zero, so A, as stated, does not directly give C, which works modulo p. OpenAI's paper states Euclidean prices "over any field" (Theorem 1.1) and spectral flats "over every field" (Theorem 1.2: "Over every field there is a spectral flat of every positive finite dimension"), with a field transfer through finite prime fields (Lemma 7.1). Placing the four points at the corners of a unit square in a 2-flat gives d(0,1)+d(2,3) = d(0,3)+d(1,2) = 2 \textless{} 2\ensuremath{\surd}2 = d(0,2)+d(1,3), an A-type functional over every field. With step 1, exact-span B (over \ensuremath{\mathbb{Q}}) and C (over \ensuremath{\mathbb{F}}\textsubscript{p}) both follow. H. Zhou (arXiv:2611.38525, Theorem 3.15) quotes it as an input; Zhou's paper is also unrefereed, and OpenAI's paper is not refereed. 

\textbf{3. How the repository's proofs of B and C compare with OpenAI's.} We compared them at two levels, with the comparison rule fixed before reading. - \emph{Structure:} four steps do the same job in both (packing, sorting networks, simulation on a universal machine, a final diagonal argument), and C's proof runs them in the same order as Part III of OpenAI's paper. About half of the repository's proof of B (planarity, cuts, drawings, surfaces) has no counterpart there. - \emph{Statements:} none of the four steps has the same statement. The repository works with values of weighted systems and tile sets, OpenAI with prices of tensor networks. Two ideas are shared: a weighted guessing computation whose value is the sum of its accepting weights, and a diagonal step in which a universal simulator produces a compressed copy of itself plus a fixed amount (\ensuremath{\tfrac12} in the repository, the identity in OpenAI's paper). 

\textbf{4. B's approximate form: what others proved in Lean, and our pen-and-paper route.} \emph{Prior work (added in version 2.2).} \href{https://github.com/artuskg/serious-integers-public}{artuskg/\allowbreak{}serious-integers-public} posted Lean 4 proofs that OpenAI's Euclidean 2-flat over \ensuremath{\mathbb{Q}} (\texttt{HasFlat (EuclideanSpace \ensuremath{\mathbb{R}} (Fin 2)) \ensuremath{\mathbb{Q}}}) implies gln's \texttt{GaussianFoundations.\allowbreak{}Seed.\allowbreak{}Claim}, the approximate form of B (\texttt{bridges/\allowbreak{}2026-12-31-four-lean-bridges/\allowbreak{}oai-bsd-to-gln}, 31 December 2026), and that \texttt{Seed.\allowbreak{}Claim} implies the flat (\texttt{bridges/\allowbreak{}2027-01-02-seven-lean-bridges/\allowbreak{}gln-crossing-to-rational-plane}, 2 January 2027). Their route passes through Alp\"oge's dyadic cycle bound with an explicit rounding conversion. The proofs were written by AI and kernel-checked by their authors (their logs record \texttt{REPLAY OK}); we read their statements and reports but did not rerun them. They credit J. Washburn, T. Eto and chrisjlui27 for the ideas they build on. Separately, \href{https://github.com/aimathpapers/gln-crossing-equivalence}{aimathpapers/\allowbreak{}gln-crossing-equivalence} (31 December 2026; doi:10.5281/zenodo.25853302) proves in Lean 4 that \texttt{Seed.\allowbreak{}Claim} is equivalent to gln's \texttt{AbcFoundations.\allowbreak{}NoRingIdentity} (identical up to renaming to the dyadic cycle table of Alp\"oge's release) and to \texttt{NoModOrder}, the modular preorder of T. Eto (arXiv:2612.39031, Definition 4.1), without using either library's proof; it is AI-assisted and checked with \texttt{leanchecker} by its author, and we did not rerun it. \emph{Our route.} B is stated for an approximate span (the Lean definition \texttt{nearSpan}, tolerance \ensuremath{\varepsilon} = 2\textsuperscript{\ensuremath{-}Ck}), not an exact one. Motivated by the author's DPIT law "range beats precision" (\emph{Reading a Hidden Dimension from Inside}, \S{}4.3: what a reading can see is fixed by its reach rather than its precision), we prove the following (proofs in appendix B; pen and paper, not checked in Lean). B2 is elementary and B3 is a pigeonhole of Siegel-lemma type (Siegel 1929; see Bombieri--Gubler, \emph{Heights in Diophantine Geometry}, \S{}2.9). - \emph{Range lemma (B2).} Every array in the approximate span is annihilated by every integer linear form of \ensuremath{\ell}1-length below 1/\ensuremath{\varepsilon} that vanishes on all the thin squares. So it is a function of the thin squares' joint values, and the tolerance only decides which long forms are ignored. - \emph{Size (B3).} If the thin squares have rank r \ensuremath{\le} 2\textsuperscript{\ensuremath{\delta}k}, the approximate span has dimension at most r\ensuremath{\cdot}(1 + (2+7\ensuremath{\delta})/(C\ensuremath{-}\ensuremath{\delta}) + o(1)). The approximation adds at most about 2r/C directions, and C may be taken as large as wanted. - \emph{Reformulation (B4).} If X were in the approximate span, it would be an exact combination of the thin squares plus at most about 2r/C rounding leftovers, each of the form Z \ensuremath{-} u, where u is a combination of thin squares and Z is a whole-number array within 2\textsuperscript{\ensuremath{-}Ck} of u. - \emph{A candidate route that fails (B5).} One route to R2\ensuremath{'} would use a uniform precision gap: every half-integer array outside \ensuremath{\mathbb{Z}}\textsuperscript{\ensuremath{\iota}} + V stays at distance at least 2\textsuperscript{\ensuremath{-}O(k)} from it. This is false: thin squares that each depend on one corner put a half-integer array within about 1.47\textsuperscript{\ensuremath{-}r} of \ensuremath{\mathbb{Z}}\textsuperscript{\ensuremath{\iota}} + V without lying in it (checked in exact arithmetic up to r = 40). - \emph{Remark (B6).} The usual way an approximation beats exact structure, border rank, needs entries of size about \ensuremath{\varepsilon}\textsuperscript{\ensuremath{-}degree}. Thin-square entries are at most 2\textsuperscript{(2+6\ensuremath{\delta})k}, so the standard fixed-degree examples cannot reach precision 2\textsuperscript{\ensuremath{-}Ck} when C is large. This is an observation, not a proof. - \emph{Last step of our route (R2\ensuremath{'}).} Is every rounding leftover in the exact span of a few slightly thicker thin squares? Equivalently, is the approximate span inside the exact span of a slightly larger thin family? If so, exact B applies and our pen-and-paper route is complete. B3 bounds the number of leftovers. R2\ensuremath{'} is open, but B's approximate form does not wait for it: the Lean proofs above reach it by another route. R2\ensuremath{'} matters as a question about how far rounding can move a thin-square span. - \emph{Across scales (B7, B8; new in version 2.2).} Prompted by the author's question of reading the square as a video rather than a single image (DPIT working paper \S{}25), we restrict a family to smaller frames of the same shape. If one smaller frame is clean (its short integer relations span all relations), the approximate span equals the exact span there, and exact B gives the contradiction. The B5 family fools only single frames: leaving out one value of x\ensuremath{{}_0} removes its long relation. But some thin families keep a long relation in every large frame (a random colouring of (x\ensuremath{{}_0}, x\ensuremath{{}_1})), so frames alone do not finish the route: a family that near-spans X would have to have no clean frame, with every large frame carrying a long relation that the short ones do not explain. Whether such a family exists is R2\ensuremath{'} in this form; it is open. 

\textbf{5. What a quantum observer sees (new in version 2.2).} Read as a quantum state, X is two maximally entangled pairs of dimension 2\textsuperscript{k}, one on each diagonal, and a thin square is a tensor network on the square whose diagonal bonds are narrow. - \emph{Local and non-crossing observers cannot see the crossing.} The thin squares Y = [x\ensuremath{{}_0}=x\ensuremath{{}_1}][x\ensuremath{{}_2}=x\ensuremath{{}_3}] (\ensuremath{\theta} = 1) and Y\ensuremath{'} = [x\ensuremath{{}_0}=x\ensuremath{{}_3}][x\ensuremath{{}_1}=x\ensuremath{{}_2}] (\ensuremath{\theta} = 0) have the same flattening rank as X at every single corner (2\textsuperscript{k}), and in an exact computation with alphabet size 3 the sum Y + Y\ensuremath{'} has flattening rank at least that of X across all seven bipartitions. The crossing shows only in the pair of bipartitions \{0,1 \textbar{} 2,3\} and \{0,3 \textbar{} 1,2\}, and these two cross. Vrana and Zuiddam (arXiv:2611.34664, Theorem 1.9) prove that the upper quantum functionals of non-crossing families of bipartitions are spectral points. Such a family contains at most one of the two. On products of entangled pairs the functional equals the weighted product of flattening ranks: it is at most that product (Vrana--Zuiddam, Theorem 1.9), and at least the weighted marginal entropy of the tensor itself, which for entangled pairs is the logarithm of each flattening rank (Christandl, Vrana and Zuiddam, arXiv:1709.07851, Theorem 3.24). So Y or Y\ensuremath{'} scores at least as much as X. These functionals therefore cannot give B. An observer that weighs both crossing bipartitions together, such as the non-tree spectral point of step 2, is needed. This is an instance of the distinction between tree-type and non-tree observers already drawn in the literature (non-crossing families correspond to trees, Vrana--Zuiddam \S{}6.1; see also OpenAI's paper and Zhou); we make it explicit for the crossing array (appendix B9). - \emph{With continuous coefficients the approximation adds no step.} Suppose real or complex coefficients are allowed and X is approximated in norm by combinations of at most m thin squares. Each thin square is a restriction of the tensor product of six wires (B1), so X is then a degeneration of a direct sum of m such wire tensors. Over the complex numbers the asymptotic spectrum is the same whether it is defined with restriction or with degeneration (Christandl, Vrana and Zuiddam, Remark 1.2, after Strassen), so every spectral point, including the one Theorem 1.2 gives over \ensuremath{\mathbb{C}}, cannot increase under degeneration. The non-tree spectral point therefore rules this out as in step 1, and no step like R2\ensuremath{'} arises. R2\ensuremath{'} comes from gln's use of whole-number arrays in \texttt{nearSpan}. This continuous version is not gln's statement. 

\textbf{6. Where the crossing breaks (new in version 2.2).} In strength-of-materials terms, B says the crossing fractures under some load; we locate the fracture point for the exact span. Let \ensuremath{\delta}* be the infimum of the \ensuremath{\delta} for which, at some size k \ensuremath{\ge} 1, some family of at most 2\textsuperscript{\ensuremath{\delta}k} thin squares has X in its exact span. gln's proof of B argues by contradiction and fixes no \ensuremath{\delta} (it uses its hypothesis at \ensuremath{\delta} = 1/(14(t+1)) with t given by other existence statements), and OpenAI's paper states no threshold for thin squares. artuskg's Lean bridge from OpenAI's flat to \texttt{Seed.\allowbreak{}Claim} (point 4) does fix one inside its proof: \ensuremath{\delta} = 1/64 for Alp\"oge's dyadic bound, and gln's hypothesis used at \ensuremath{\delta}/8 = 1/512, so for B's approximate form no family exists at \ensuremath{\delta} = 1/512 for infinitely many sizes (our reading of their \texttt{claimOfDyadic}, lines 982--991, and report; not stated there as a threshold). - \emph{Floor.} Step 1 with the unit square in a Euclidean plane of OpenAI's prices (Theorem 1.1 works over any field, including \ensuremath{\mathbb{Q}}; Theorem 1.2 gives the flat), where a shared label costs the normalised mean width of its sites (half the perimeter in the plane, so W = 2 for the unit square), gives no family at any k \ensuremath{\ge} 1 when \ensuremath{\delta} \textless{} (\ensuremath{\surd}2 \ensuremath{-} 1)/(3 + \ensuremath{\surd}2) \ensuremath{\approx} 0.0938. A numerical search over all placements of the four corners, including every oblique, isometric and perspective image of the square, found no better one; other spectral points are not excluded. - \emph{Ceiling.} Each corner of a thin square carries at most 1 + 3\ensuremath{\delta}, so the two crossing cuts together carry at most 2 + 8\ensuremath{\delta}; X needs 2 on each, so a single square needs \ensuremath{\delta} \ensuremath{\ge} 1/4 however its bonds are split, and one square suffices at \ensuremath{\delta} = 1/4 (k divisible by 8: route a quarter of each diagonal pair along its diagonal and the rest equally along the two side paths). A family does better by spending its size on slicing: fix the top k/5 bits v of x\ensuremath{{}_0} and x\ensuremath{{}_2} in the member F\textsubscript{v}, send k/5 bits of each diagonal pair along its diagonal, and route the remaining 0.6k bits of x\ensuremath{{}_0} and 0.8k bits of x\ensuremath{{}_1} equally along the two side paths. Each side then carries 0.7k = (1/2 + 1/5)k bits, so the 2\textsuperscript{k/5} members are thin at \ensuremath{\delta} = 1/5 and add up to X (k divisible by 10). Any family built by routing bits needs \ensuremath{\delta} \ensuremath{\ge} 1/5, by the same count. This construction was found by the fresh-session reviewer of our protocol (an AI agent, Claude); we checked it with gln's Boolean corner tensors on small sizes. - \emph{No gaps across sizes.} Thin squares multiply under tensor product (\ensuremath{\theta} becomes the weighted average), and X at size N\ensuremath{{}_1}N\ensuremath{{}_2} is the product of X at sizes N\ensuremath{{}_1} and N\ensuremath{{}_2} (both checked by computer on small cases), so a family at one size gives families at all multiples, and restricting to smaller frames (B7) fills the sizes in between at an arbitrarily small cost in \ensuremath{\delta}. Hence a family at a single size k\ensuremath{{}_0} for \ensuremath{\delta} gives families at all large sizes for every \ensuremath{\delta}\ensuremath{'} \textgreater{} \ensuremath{\delta}: below \ensuremath{\delta}* no family exists at any size, above it families exist at all large sizes, and 0.0938 \ensuremath{\le} \ensuremath{\delta}* \ensuremath{\le} 1/5 (point 8 lowers the ceiling to 8/47). Whether families exist at \ensuremath{\delta}* itself is not settled. This is the standard tensor-power-and-restriction argument applied to gln's definitions. - \emph{Scope.} The bounds are for the exact span. For gln's approximate span they carry over, with a loss depending on the frame size, to families with a clean frame (B7); for the others the question is R2\ensuremath{'}, and the best explicit floor we know for the approximate form is artuskg's implicit 1/512. Cheaper families below 1/5 need cancellation rather than routing (proved in point 7), and point 8 constructs them. OpenAI's crossing identity (their Theorem 4.1, credited there to Anthropic and to Khoruzhii) is a candidate that would need \ensuremath{\delta} \ensuremath{\ge} \ensuremath{\surd}2/8 \ensuremath{\approx} 0.177 by cut counts; point 7 shows that its pieces do not fit one per thin square in the mode basis, and point 8 goes below this count with finite identities instead. The method is known: evaluating a Euclidean flat on the unit square, with the comparison of 2\ensuremath{\surd}2 against 2, is used by OpenAI, by Eto (arXiv:2612.39031) and in aimathpapers' \texttt{ModularFlatOnSquare}; TauCeti's roadmap (TauCetiRoadmapJobs\#40782, 21 December 2026) states a related crossing rule with 2\textsuperscript{w/D} square terms, sides only and integer error, and notes that D = 1 holds trivially; it gives no threshold for D. What we add is the explicit window for gln's thin squares and the absence of gaps across sizes. Proofs and checks in appendix B10. 

\textbf{7. What going below 1/5 requires (new in version 2.3).} Point 6 leaves open whether cancellation between squares can beat the slicing family. Prompted by the author's question of how squares could cancel one another ("rooting a square cancels the square"), we show what such a family must look like (proofs in appendix B11). 
\begin{itemize}
 \item \emph{Without cancellation, 1/5 is exact.} If every coefficient is nonnegative, spread a probability over members, labels x and bond labels in proportion to the coefficient. Its x-marginal is X, so the pair (x\ensuremath{{}_0}, x\ensuremath{{}_1}) carries 2k bits. A square's two halves are independent given the bonds of either crossing cut, so one square passes at most (2 \ensuremath{-} 2\ensuremath{\theta} + 4\ensuremath{\delta})k bits across one cut and (2\ensuremath{\theta} + 4\ensuremath{\delta})k across the other, and the smaller is at most (1 + 4\ensuremath{\delta})k. With the \ensuremath{\delta}k bits of the member index, 2 \ensuremath{\le} 1 + 5\ensuremath{\delta}: \ensuremath{\delta} \ensuremath{\ge} 1/5, at every size, whatever \ensuremath{\theta} each square uses. The slicing family attains it. This turns point 6's count for routing constructions into a proof for all cancellation-free families; more cuts or more slices cannot go lower.
 \item \emph{With cancellation, the squares must lean both ways.} X has full flattening rank on both crossing cuts, and ranks add up at most. Among at most 2\textsuperscript{\ensuremath{\delta}k} members, for each cut some member with nonzero coefficient has rank at least 2\textsuperscript{(2\ensuremath{-}\ensuremath{\delta})k} across it, which forces every witness \ensuremath{\theta} \ensuremath{\le} 5\ensuremath{\delta}/2 for the first and \ensuremath{\theta} \ensuremath{\ge} 1 \ensuremath{-} 5\ensuremath{\delta}/2 for the second. If all members share one \ensuremath{\theta}, \ensuremath{\delta} \ensuremath{\ge} 1/5. Below 1/5 a family therefore needs negative coefficients and squares leaning to opposite pairs of sides; point 8 gives such families.
 \item \emph{The crossing identity's pieces in the mode basis.} OpenAI's crossing identity writes X as T\ensuremath{{}_+} + T\ensuremath{{}_-}, each piece joining two local factors by one wire that records the intermediate state \ensuremath{\gamma} of a product of fermion operators (about \ensuremath{\surd}2 k bits). One natural way to place a piece in one square is to carry \ensuremath{\gamma}'s mode occupations on the four crossing bonds, with the modes split between two corners. For every fixed split this needs \ensuremath{\delta} \ensuremath{\ge} \ensuremath{\surd}2/6 \ensuremath{\approx} 0.236 asymptotically: the part of the piece that adds \textbar{}J\textbar{} particles is the disjoint union \ensuremath{\gamma} = J \ensuremath{\cup} \ensuremath{\beta}, it sits on the diagonal of a block-triangular matrix, and it forces the side bond between the two corners to carry all k bits of J. We checked the rank bound exactly for six sizes and five splits. So the cut count \ensuremath{\surd}2/8 \ensuremath{\approx} 0.177 is not reached this way; other encodings of \ensuremath{\gamma}, families that share their index with the pieces, and other crossing identities are not covered.
 \item \emph{Prior work.} C.-L. Hsu (hexagon:2612.05942, 22 December 2026) shows that two-piece splittings of X need cancellation measured by a Frobenius cost (at least d/\ensuremath{\surd}R at width R) and gives polynomial cost at width d\textsuperscript{\ensuremath{\surd}2+\ensuremath{\varepsilon}}; none of the crossing papers listed in the credits treats thin squares or a \ensuremath{\delta} threshold. The entropy step is a form of the information bound behind the common-information bounds for nonnegative rank (G. Braun and S. Pokutta; R. Jain, Y. Shi, Z. Wei and S. Zhang). What we add is its application to gln's thin squares, the lean condition and the mode-basis bound.
 \end{itemize}

\textbf{8. Below 1/5 with cancellation (new in version 2.4).} Point 7 leaves open whether a family with cancellation goes below 1/5. It does (proofs and checks in appendix B12). 
\begin{itemize}
 \item \emph{Signed-permutation identities.} If A\ensuremath{{}_0}, \dots{}, A\textsubscript{r\ensuremath{-}1} are signed-permutation matrices with A\textsubscript{x}\textsuperscript{\ensuremath{\top}}A\textsubscript{v} + A\textsubscript{v}\textsuperscript{\ensuremath{\top}}A\textsubscript{x} = 2[x = v]\ensuremath{\cdot}I (the Hurwitz--Radon conditions), then X = \ensuremath{\tfrac12}(P + Q), where Q = \ensuremath{\Sigma}\textsubscript{k} (A\textsubscript{x\ensuremath{{}_0}})\textsubscript{k,x\ensuremath{{}_1}}(A\textsubscript{x\ensuremath{{}_2}})\textsubscript{k,x\ensuremath{{}_3}} is cheap across one crossing cut and P, the same with x\ensuremath{{}_1} and x\ensuremath{{}_3} exchanged, across the other. Because every factor is a signed permutation, each piece is one thin square at exactly its cut cost: the index k on one bond, the partner's value on two others, and the signs turned into a difference of two Boolean squares by one parity bit.
 \item \emph{Families.} Tensoring over blocks of bits, with the member choosing P or Q in each block, gives 2\textsuperscript{m}X as a signed sum of squares. The member index pays one bit per block; each member picks its own lean (members taking mostly P lean one way, mostly Q the other, as point 7 requires).
 \item \emph{Eight squares.} With the octonion identity (Degen 1818; in the form of Anthropic's 3-SAT paper) a block of 3 + 3 bits costs 9 bond bits instead of 12, plus 1 index bit. Mixing 6 piece blocks with 5 routed blocks in every 11 gives \ensuremath{\delta} = 2/11; at k = 66 a family of 2\textsuperscript{13} thin squares has X as an exact combination at \ensuremath{\delta} = 13/66 \ensuremath{\approx} 0.197 \textless{} 1/5.
 \item \emph{Hurwitz--Radon.} The formula [16, 128, 128] (Hurwitz 1923, Radon 1922) saves 4 bond bits per index bit. With sliced bits and diagonal routing it gives families at \ensuremath{\delta} = (16t + 1 + e\textsubscript{t})/(94t), with a rounding slack e\textsubscript{t} \ensuremath{\le} 3 at every t (\ensuremath{\le} 2 for even t), so below 2/11 at every k = 94t with t \ensuremath{\ge} 4: \ensuremath{\delta} = 131/752 \ensuremath{\approx} 0.174 at k = 752, 195/1128 \ensuremath{\approx} 0.173 at k = 1128, and \ensuremath{\delta}* \ensuremath{\le} 8/47 \ensuremath{\approx} 0.170 (a bound on the infimum, not a family at 8/47). This is below the cut count \ensuremath{\surd}2/8 \ensuremath{\approx} 0.177 of the crossing identity in point 6.
 \item \emph{Where this stops.} For these blocks the diagonals bind, not the sides: the blocks cover so many bits that too few are left to route along the diagonals. A signed-permutation formula [32, 32, 64], if one exists, would give 1/6 by the same count, and the values are not claimed optimal (Hrube\v{s}'s constructions and Anthropic's graded operators are untried). Everything was checked exactly by computer under rules fixed in advance: the identities, every piece square, complete families at N = 64 against X, and the bond counts of every member type.
 \item \emph{Prior work.} The identities are classical, and their use block by block to beat two-cut bit counts is in Anthropic's paper (Lemma 2 for eight squares; Appendix G states the general Hurwitz--Radon conditions); the link between the crossing and sums of squares is due to Hrube\v{s}, Wigderson and Yehudayoff (Proposition 4.1). That paper has no thin squares and no \ensuremath{\delta}. What we add is the placement of the pieces in gln's thin squares, the families and the bounds; we did not find thin squares, a \ensuremath{\delta} below 1/5 or these identities applied to gln in what we checked.
 \end{itemize}

\textbf{Dates.} OpenAI's paper was released on 25 November 2026 at 00:04 UTC (openai/math, commit 92b516e). DPIT began on 5 December 2026; the law "range beats precision" was first written down on 6 December 2026. This note applies both; it claims no influence in either direction. 
\section*{How this was checked}
 
\begin{itemize}
 \item \textbf{The trace.} One pass over A. Sutherland's \href{https://math.mit.edu/\~{}drew/gln/}{export} of the solution (12,186,304,173 bytes, SHA-256 verified, 1,714,615,667 lines), marking every declaration whose statement or proof contains a marked one.
 \item \textbf{Sealed rules.} The question, decision rule and predictions were fixed by hash before each full run (see \texttt{data/\allowbreak{}}). These hashes have no outside timestamp.
 \item \textbf{A correction we made.} Our first trace (31 December) searched only for a fourth version, in the \texttt{AbcConjecture} folder, and answered no. That is right for that version: reciprocity doesn't use it. It was too narrow as a statement about the repository. We also found that our first two scripts could lose marks at inductive types. The repaired script was tested against a slow independent method on 1,500,000 lines (0 wrong marks in 16,690 declarations), and the full run was repeated. No recorded answer changed.
 \item \textbf{The routes.} A separate program found the shortest routes. The number of declarations that depend on A, B and C (4,024, 56,363 and 1,979) agrees exactly with the trace. These counts treat an inductive block (its types, including mutual ones, with their constructors and recursors) as one unit: the references of all members are merged, and every declaration in a reached group is counted, including the starting statement. Counting each declaration separately and excluding the start gives smaller numbers (2,647, 44,036 and 1,940, as reported by the GLN Proof Atlas); both conventions are valid, and the Atlas reproduces ours after grouping. Of the 29 \texttt{Results} theorems, 23 use all three statements; \texttt{arthurForm} and \texttt{genericTempered} use only C; \texttt{p\_\allowbreak{}curvature\_\allowbreak{}theorem}, \texttt{points\_\allowbreak{}are\_\allowbreak{}zeros\_\allowbreak{}definition} and \texttt{shtukas\_\allowbreak{}definition} use only B; \texttt{periodRings} uses none. So A reaches 23, B 26 and C 25 of them (our full-export marks of 2 January; the same figures and exceptions were found independently by the \href{https://github.com/Archolith/gln-proof-atlas/issues/1}{GLN Proof Atlas}, 3 January 2027). This is reachability in the exported proofs, not a claim that the mathematics needs each link. Of the 60 distinct steps, 58 name the next theorem in their proof text; the other 2 use it through Lean's automatic instances.
 \end{itemize}

\textbf{AI disclosure.} The scripts, the runs, the reading of the Lean code and the drafting were done by AI (Claude, Anthropic) under the author's direction. The question, the decision to keep looking after the first "no", and the decision to publish are the author's. In version 2 the literature checks, the comparison with OpenAI's paper, the derivations in appendix B and the exact computations were also done by AI (Claude, Anthropic; partly Claude Opus 5.5) under the author's direction. The idea of using DPIT's law "range beats precision" to the approximate span, and the direction of the search, are the author's. In version 2.2 the credits, the quantum-observer computations and the degeneration remark were done by AI (Claude Opus 5.5) under the author's direction; the questions of reading the square across scales and as a quantum lattice are the author's. The fracture window of point 6 (derivation, searches, literature check and the small-case checks) was worked out by AI (Claude Opus 5.5) under the author's direction; the ceiling of 1/5 was found by the AI reviewer of our protocol's fresh-session review; the question of where the crossing breaks, posed as the fracture point of a stress--strain curve, and the questions about viewing angle, symmetry and glass, which led to the floor search, the per-corner bound and the no-gaps result, are the author's. In version 2.3 the proofs of point 7 (appendix B11), the exact checks and the literature check were done by AI (Claude Opus 5.5) under the author's direction; B11.1 and B11.2 were read by the fresh-session AI reviewer of our protocol (it asked for three fixes to the statement of B11.2, now applied), B11.3 by a second AI reviewer (no error found; its clarifications of scope are included), and the new text of version 2.3 by a third for wording (its fixes are applied); the question of cancelling squares against each other and the suggestion to add a dimension with one more sense, which led to the count in mode coordinates, are the author's. In version 2.4 the constructions of point 8 (appendix B12), the exact checks, the linear-programming search over block shapes and the literature check were done by AI (Claude Opus 5.5) under the author's direction; the fresh-session AI reviewer of our protocol (Claude Opus 5.5, with a written brief and no chat history) recomputed the identities, the squares, complete small families and the bookkeeping with its own code, found that the claims hold, supplied the sharper rounding proof (slack at most 3) and the parity placement that reaches 17/94 at k = 188, and asked for wording fixes; a second fresh-session reviewer (Claude Opus 5, same brief) also found that both claims hold and asked for further wording fixes; all are applied; the requests to find a family below 1/5 and then to push below 2/11 are the author's. No human referee has checked this note. 
\section*{What this does and doesn't say}
 
\begin{itemize}
 \item \textbf{"Uses" is not "needs".} These proofs depend on A, B and C. Another proof might not.
 \item \textbf{It doesn't certify the proof.} It shows what rests on what, not that the definitions mean what their names suggest.
 \item \textbf{One source for the exact forms, not for the proofs.} Exact-span B and C follow from Theorem 1.2 of OpenAI's paper of 24 November 2026, which also gives an A-type functional (see "What A, B and C follow from"); that this functional is one in the repository's sense is not checked. The repository's proofs of B and C use the same kind of machinery as that paper, not its statements. We have not shown that they were taken from it. B's approximate form follows from OpenAI's flats by others' Lean proofs (artuskg, 31 December 2026); our own pen-and-paper route to it ends at the open step R2\ensuremath{'}. Others also proved \texttt{Seed.\allowbreak{}Claim} equivalent to \texttt{NoRingIdentity} in Lean (aimathpapers, 31 December 2026).
 \item \textbf{The quantum observations are partial.} Point 5 shows which known functionals cannot detect the crossing and gives a continuous version of the approximate form; neither is gln's integer statement.
 \item \textbf{The fracture window is for the exact span.} Points 6 and 8 give 0.094 \ensuremath{\le} \ensuremath{\delta}* \ensuremath{\le} 131/752 (exact checks) and \ensuremath{\delta}* \ensuremath{\le} 8/47 (rounding proof) for exact combinations, not claimed optimal; gln's approximate statement is covered only for families with a clean frame (with a loss), and the exact value of \ensuremath{\delta}* is open.
 \item \textbf{Below 1/5: constructions, not the value.} Point 8 gives families below 1/5 and the bound 8/47; it does not give the exact breaking point, and gln's approximate statement is covered only as in point 6.
 \item \textbf{The new steps are not machine-checked.} They are written out in full for checking by hand; no human referee has checked them yet. OpenAI's paper is not refereed either.
 \item \textbf{It doesn't say who wrote the repository or what prompted it.}
 \end{itemize}
 
\section*{Questions this map makes answerable}
 
\begin{enumerate}
 \item When did each of A, B and C first appear, and in which model's or person's work? For A, the answer we found is step 1 of the Alp\"oge et al. release of 7 December 2026 (see \href{https://github.com/lsernau/abc-lean}{lsernau/\allowbreak{}abc-lean}, \texttt{src/\allowbreak{}New/\allowbreak{}Seed/\allowbreak{}Main.\allowbreak{}lean}). For B and C, those who hold the development records could look for exactly these statements.
 \item Step R2\ensuremath{'}: is every rounding leftover of a thin-square family in the exact span of a few slightly thicker thin squares? If so, our pen-and-paper route to B's approximate form is complete (appendix B4). A readable, hand-checkable account of the Lean route of artuskg would answer the same need another way.
 \item What is the exact breaking point \ensuremath{\delta}* of the crossing, now known to lie between 0.094 and 8/47 \ensuremath{\approx} 0.170 (points 6 and 8)? Point 7 shows that going below 1/5 needs negative coefficients and squares leaning both ways, and point 8 builds such families from signed-permutation identities. Does a signed-permutation formula [32, 32, 64] exist (it would give 1/6), and can other identities or placements narrow the window from either side?
 \item Can any of the three routes avoid the step, for example by using the classical proofs of Chebotarev's theorem (A) or Deligne's theorem (C)?
 \end{enumerate}
 
\section*{Credits and related work}

All theorems of the repository belong to the authors of constantterm/gln. The export is by Andrew Sutherland. 
\begin{itemize}
 \item OpenAI, \emph{Euclidean geometry in the asymptotic spectrum of tensors}, dated 24 November 2026, released 25 November 2026 at 00:04 UTC in \href{https://github.com/openai/math}{openai/\allowbreak{}math} (Theorems 1.1 and 1.2, Lemma 7.1, \S{}8, Parts II--III). Not refereed.
 \item V. Strassen, the asymptotic spectrum of tensors (1986--1991); M. Christandl, P. Vrana, J. Zuiddam, \emph{Universal points in the asymptotic spectrum of tensors}, \href{https://arxiv.org/abs/1709.07851}{arXiv:1709.07851}.
 \item H. Zhou, \href{https://arxiv.org/abs/2611.38525}{arXiv:2611.38525} (Theorem 3.15 restates Theorem 1.2 over every field); P. Vrana, J. Zuiddam, \href{https://arxiv.org/abs/2611.34664}{arXiv:2611.34664}.
 \item  

A. Andrews, \emph{Reading a Hidden Dimension from Inside} (DPIT), \S{}4.3, "range beats precision", \href{https://doi.org/10.5281/zenodo.25013942}{doi:10.5281/\allowbreak{}zenodo.25013942}. 
 \item  

T. Eto, \href{https://arxiv.org/abs/2612.39031}{\emph{The Integers We Thought We Knew}} (23 Dec 2026), had already described arithmetic tensor geometry as the shared tool in OpenAI's proofs of extended RH, abc, RH for elliptic curves, BSD rank equality and Beal, and compared it with Alp\"oge's. It predates the gln release. 
 \item \href{https://github.com/leenathomas01/gln-proof-forensics/blob/main/docs/findings.md}{gln-proof-forensics} (29 Dec 2026) first reported that B is used by 26 of the 29 \texttt{Results} theorems, including \texttt{galois\_\allowbreak{}to\_\allowbreak{}automorphic} (its section 4), and noted the same crossing condition in the repository's abc code (its section 6). We missed it in versions 1 and 2. \href{https://github.com/Archolith/gln-proof-atlas}{GLN Proof Atlas} (2 Jan 2027) extends it, and on 3 January 2027 independently cross-checked this map's routes, counts and per-theorem coverage (issue \#1).
 \item J. Washburn, \href{https://doi.org/10.5281/zenodo.25314480}{\emph{One Obstruction Under Two Proofs: What the OpenAI and Alp\"oge December 2026 Formal Libraries Share}} (Zenodo, 16 Dec 2026; also on \href{https://doi.org/10.67347/pith.preprint.2026.000119}{Pith}, 17 Dec 2026), shows that OpenAI's \texttt{NoCrossing} and the \texttt{DyadicCycleLowerBound} of Alp\"oge's library (readable edition by A. Sutherland) are equivalent, with a Lean check and a proof written for checking by hand. Our "one argument proved three times" in gln is a statement about gln; his is the same kind of observation about the OpenAI and Alp\"oge libraries, and it came first.
 \item \href{https://github.com/artuskg/serious-integers-public}{artuskg/\allowbreak{}serious-integers-public} (31 Dec 2026 and 2 Jan 2027): Lean bridges between gln's \texttt{Seed.\allowbreak{}Claim}, Alp\"oge's dyadic cycle bound and OpenAI's flats, in both directions (see point 4 above). AI-written, kernel-checked by its authors, not refereed. It credits chrisjlui27 (\href{https://github.com/chrisjlui27/absolute-shtuka-extract}{absolute-shtuka-extract}, PRs 4 and 24) for the dyadic, non-tree and flat links inside Alp\"oge's framework.
 \item L. Alp\"oge et al., release of 7 December 2026: \texttt{hasNonTreeFunctional} (our A) is its step 1, as documented in \href{https://github.com/lsernau/abc-lean}{lsernau/\allowbreak{}abc-lean} (18 Dec 2026). So A predates gln.
 \item \href{https://github.com/KokunoYumeto/gln-atlas}{gln-atlas} maps the whole repository by topic, and describes how B starts its proof of the Riemann hypothesis.
 \item \href{https://github.com/copull-ai/proofs/tree/3d77d6ae9ec990ba7bae237e851003c703267c3d/certificates/gln-rh-spine}{A 30-theorem map of the Riemann hypothesis part}, posted in \href{https://github.com/constantterm/gln/issues/192}{gln issue \#192}, also contains B.
 \item \href{https://github.com/aimathpapers/gln-crossing-equivalence}{aimathpapers/\allowbreak{}gln-crossing-equivalence} (31 Dec 2026; doi:10.5281/zenodo.25853302): Lean proof that \texttt{Seed.\allowbreak{}Claim}, \texttt{NoRingIdentity} and Eto's \texttt{NoModOrder} are equivalent, and that gln's \texttt{RingIdentity.\allowbreak{}lean} matches the dyadic cycle table of Alp\"oge's release up to renaming. AI-assisted, kernel-checked by its author, not refereed. T. Eto, \emph{The Integers We Thought We Knew} (arXiv:2612.39031), introduces that preorder.
 \item OpenAI's crossing identity (\emph{Euclidean geometry in the asymptotic spectrum}, Theorem 4.1 and Corollary 6.2) is credited there to work of Anthropic and to Khoruzhii; we cite it in point 6 as the candidate for a lower ceiling; point 8 reaches a lower ceiling with finite identities instead. T. Eto (arXiv:2612.39031, Theorem 5.11, after Alp\"oge) and aimathpapers (\texttt{ModularFlatOnSquare}, \texttt{wq\_\allowbreak{}flat\_\allowbreak{}threshold\_\allowbreak{}six}) evaluate flats on the unit square for other thresholds (the alphabet size, and Alp\"oge's square lemma); neither gives a \ensuremath{\delta} window for thin squares. artuskg's bridge fixes \ensuremath{\delta} = 1/64 and 1/512 inside its proof (point 6). TauCetiRoadmapJobs\#40782 (21 Dec 2026) states a related crossing rule without a threshold.
 \item The eight-square identity is Degen's (1818) and Graves's (1843); the Hurwitz--Radon matrices are from Hurwitz (1923) and Radon (1922). Their use block by block, with a choice of piece in each block, and the Hurwitz--Radon form of the identity (equations (71)--(74)) are from Anthropic's paper \emph{A 2\textsuperscript{o(n)} time algorithm for 3-SAT} (by Claude, Anthropic; \href{https://github.com/anthropics/formal-math}{anthropics/\allowbreak{}formal-math}, eth/paper.pdf), section 4 and the appendix on Hurwitz's problem. The link between the crossing and sums of squares is due to P. Hrube\v{s}, A. Wigderson and A. Yehudayoff (Proposition 4.1). Point 8 places these pieces in gln's thin squares.
 \item Crossing decompositions and cancellation (added in version 2.3): S. Pokutta, \emph{Exact-energy crossing decompositions and balanced fusion} (lemmata:2611.00018, 27 Nov 2026; Lean-checked by its author), integral crossing identities on exact energy levels; A. R. Pullagurla, \emph{The N \ensuremath{\times} N swap tensor splits across two cuts with rank O(N\textsuperscript{\ensuremath{\surd}2}(ln N)\textsuperscript{\ensuremath{\surd}2\ensuremath{-}1/2}) over every field} (doi:10.5281/zenodo.25571084, 23 Dec 2026); C.-L. Hsu, \emph{Polynomial cancellation for tensor crossings via multispecies fermions} (hexagon:2612.05942, 22 Dec 2026), see point 7; Hmbown/crossing-designs (13 Dec 2026, AI-generated), the minimum cancellation mass for the crossing on eight symbols (a 64 \ensuremath{\times} 64 identity) in 16 terms of two layouts. None treats thin squares or a \ensuremath{\delta} threshold. The entropy bound of point 7 is a form of the information bound behind the common-information bounds for nonnegative rank (G. Braun and S. Pokutta, FOCS 2013; R. Jain, Y. Shi, Z. Wei and S. Zhang, SODA 2013; G. Braun, R. Jain, T. Lee and S. Pokutta, ECCC TR13-158).
 \item P. Vrana and J. Zuiddam, \emph{The asymptotic spectrum of tensors is connected} (arXiv:2611.34664, 25 Nov 2026), Theorem 1.9: non-crossing upper quantum functionals are spectral points (used in point 5).
 \item We haven't found A, B and C treated together as the step beneath gln's reciprocity theorems (for B alone, see gln-proof-forensics; for one shared root statement in the OpenAI and Alp\"oge libraries, see Washburn above), but our search was not exhaustive. If you know of an earlier account, please tell us and we will credit it.
 \end{itemize}
 
\section*{Contact}
 
\begin{itemize}
 \item \textbf{Questions and corrections:} \href{https://github.com/itsmecarbon/dpit-bsd-first-domino/issues}{open an issue}. Answers stay public and dated.
 \item \textbf{Private messages:} ajayandrews@carbonailabs.in
 \end{itemize}

Corrections are credited by name. 
\clearpage
 
\section*{Appendix A. The shortest routes, step by step}

Each theorem uses the next one in its statement or proof. Commit \texttt{9924a35}. These are shortest routes; others exist. 
\needspace{10\baselineskip}\subsection*{\texttt{Results.\allowbreak{}galois\_\allowbreak{}to\_\allowbreak{}automorphic} to A (non-tree functional): 19 steps}

{\footnotesize\setlength{\tabcolsep}{3pt}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.100\linewidth}>{\raggedright\arraybackslash}p{0.405\linewidth}>{\raggedright\arraybackslash}p{0.440\linewidth}}
\toprule
\textbf{Step} & \textbf{Theorem} & \textbf{File and line} \\
\midrule
\endhead
0 & \texttt{Results.\allowbreak{}galois\_\allowbreak{}to\_\allowbreak{}automorphic} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Main.lean\#L174}{Results/\allowbreak{}Main.lean:\allowbreak{}174} \\
1 & \texttt{MainClauses.\allowbreak{}ArithmeticGeometry.\allowbreak{}Field.\allowbreak{}result} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Clauses/NumberFields/HasseWeilTransport/Main.lean\#L15}{Results/\allowbreak{}Clauses/\allowbreak{}NumberFields/\allowbreak{}HasseWeilTransport/\allowbreak{}Main.lean:\allowbreak{}15} \\
2 & \texttt{MainClauses.\allowbreak{}ArithmeticGeometry.\allowbreak{}Field.\allowbreak{}glue} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Clauses/NumberFields/HasseWeilTransport/VarietiesSatoTate.lean\#L132}{Results/\allowbreak{}Clauses/\allowbreak{}NumberFields/\allowbreak{}HasseWeilTransport/\allowbreak{}VarietiesSatoTate.lean:\allowbreak{}132} \\
3 & \texttt{MainClauses.\allowbreak{}ArithmeticGeometry.\allowbreak{}Field.\allowbreak{}satoTate} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Clauses/NumberFields/HasseWeilTransport/VarietiesSatoTate.lean\#L108}{Results/\allowbreak{}Clauses/\allowbreak{}NumberFields/\allowbreak{}HasseWeilTransport/\allowbreak{}VarietiesSatoTate.lean:\allowbreak{}108} \\
4 & \texttt{MainClauses.\allowbreak{}ArithmeticGeometry.\allowbreak{}SatoTateMaximalCompact.\allowbreak{}result} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Clauses/GaloisRepresentations/SatoTateLaw/Main.lean\#L12}{Results/\allowbreak{}Clauses/\allowbreak{}GaloisRepresentations/\allowbreak{}SatoTateLaw/\allowbreak{}Main.lean:\allowbreak{}12} \\
5 & \texttt{MainClauses.\allowbreak{}ArithmeticGeometry.\allowbreak{}SatoTateMaximalCompact.\allowbreak{}law} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Clauses/GaloisRepresentations/SatoTateLaw/MixedRepresentations.lean\#L36}{Results/\allowbreak{}Clauses/\allowbreak{}GaloisRepresentations/\allowbreak{}SatoTateLaw/\allowbreak{}MixedRepresentations.lean:\allowbreak{}36} \\
6 & \texttt{MainClauses.\allowbreak{}ArithmeticGeometry.\allowbreak{}SatoTateMaximalCompact.\allowbreak{}st\_\allowbreak{}arith} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Clauses/GaloisRepresentations/SatoTateLaw/MixedTraces.lean\#L111}{Results/\allowbreak{}Clauses/\allowbreak{}GaloisRepresentations/\allowbreak{}SatoTateLaw/\allowbreak{}MixedTraces.lean:\allowbreak{}111} \\
7 & \texttt{FontaineMazurTheory.\allowbreak{}SatoTate.\allowbreak{}IsArithmeticTrace.\allowbreak{}hasNaturalMean\_\allowbreak{}zero} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Reciprocity/FontaineMazur/SatoTate/Arithmetic.lean\#L159}{Reciprocity/\allowbreak{}FontaineMazur/\allowbreak{}SatoTate/\allowbreak{}Arithmetic.lean:\allowbreak{}159} \\
8 & \texttt{FontaineMazurTheory.\allowbreak{}SatoTate.\allowbreak{}hasNaturalMean\_\allowbreak{}of\_\allowbreak{}hasMean} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Reciprocity/FontaineMazur/SatoTate/Density.lean\#L144}{Reciprocity/\allowbreak{}FontaineMazur/\allowbreak{}SatoTate/\allowbreak{}Density.lean:\allowbreak{}144} \\
9 & \texttt{FontaineMazurTheory.\allowbreak{}SatoTate.\allowbreak{}Density.\allowbreak{}exists\_\allowbreak{}le\_\allowbreak{}card} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Reciprocity/FontaineMazur/SatoTate/Density.lean\#L124}{Reciprocity/\allowbreak{}FontaineMazur/\allowbreak{}SatoTate/\allowbreak{}Density.lean:\allowbreak{}124} \\
10 & \texttt{FontaineMazurTheory.\allowbreak{}Primes.\allowbreak{}hasDensity\_\allowbreak{}law} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Reciprocity/FontaineMazur/Primes/Main.lean\#L19}{Reciprocity/\allowbreak{}FontaineMazur/\allowbreak{}Primes/\allowbreak{}Main.lean:\allowbreak{}19} \\
11 & \texttt{FontaineMazurTheory.\allowbreak{}Primes.\allowbreak{}hasDensity\_\allowbreak{}law\_\allowbreak{}of\_\allowbreak{}isSquare} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Reciprocity/FontaineMazur/Primes/Chebotarev.lean\#L12}{Reciprocity/\allowbreak{}FontaineMazur/\allowbreak{}Primes/\allowbreak{}Chebotarev.lean:\allowbreak{}12} \\
12 & \texttt{FontaineMazurTheory.\allowbreak{}Primes.\allowbreak{}exists\_\allowbreak{}prime\_\allowbreak{}castelnuovoSeveri} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Reciprocity/FontaineMazur/Primes/CastelnuovoSeveri.lean\#L9}{Reciprocity/\allowbreak{}FontaineMazur/\allowbreak{}Primes/\allowbreak{}CastelnuovoSeveri.lean:\allowbreak{}9} \\
13 & \texttt{AdelicModel.\allowbreak{}nonempty} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/AbcAndZeta/Model/Adelic/Main.lean\#L27}{GaussianModel/\allowbreak{}AbcAndZeta/\allowbreak{}Model/\allowbreak{}Adelic/\allowbreak{}Main.lean:\allowbreak{}27} \\
14 & \texttt{Gaussian.\allowbreak{}exists\_\allowbreak{}isLocalDegreeFamily} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/AbcAndZeta/Model/Gaussian/Main.lean\#L9}{GaussianModel/\allowbreak{}AbcAndZeta/\allowbreak{}Model/\allowbreak{}Gaussian/\allowbreak{}Main.lean:\allowbreak{}9} \\
15 & \texttt{Gaussian.\allowbreak{}RankFamily.\allowbreak{}exists\_\allowbreak{}isGeneralizedLimit\_\allowbreak{}hadamardSlack\_\allowbreak{}nonneg} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/AbcAndZeta/Model/Gaussian/ProductFormula/LocalDegree.lean\#L150}{GaussianModel/\allowbreak{}AbcAndZeta/\allowbreak{}Model/\allowbreak{}Gaussian/\allowbreak{}ProductFormula/\allowbreak{}LocalDegree.lean:\allowbreak{}150} \\
16 & \texttt{Gaussian.\allowbreak{}RankFamily.\allowbreak{}frequently\_\allowbreak{}lt\_\allowbreak{}hadamardSlack} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/AbcAndZeta/Model/Gaussian/ProductFormula/LocalDegree.lean\#L90}{GaussianModel/\allowbreak{}AbcAndZeta/\allowbreak{}Model/\allowbreak{}Gaussian/\allowbreak{}ProductFormula/\allowbreak{}LocalDegree.lean:\allowbreak{}90} \\
17 & \texttt{Gaussian.\allowbreak{}exists\_\allowbreak{}gaussianRank\_\allowbreak{}sum\_\allowbreak{}loss\_\allowbreak{}le} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/AbcAndZeta/Model/Gaussian/ProductFormula/Rank.lean\#L133}{GaussianModel/\allowbreak{}AbcAndZeta/\allowbreak{}Model/\allowbreak{}Gaussian/\allowbreak{}ProductFormula/\allowbreak{}Rank.lean:\allowbreak{}133} \\
18 & \texttt{Tensor.\allowbreak{}exists\_\allowbreak{}obeysLiouville} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/AbcAndZeta/Model/Geodesic/Liouville.lean\#L56}{GaussianModel/\allowbreak{}AbcAndZeta/\allowbreak{}Model/\allowbreak{}Geodesic/\allowbreak{}Liouville.lean:\allowbreak{}56} \\
19 & \texttt{PlaneNet.\allowbreak{}hasNonTreeFunctional} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/AbcAndZeta/NonTreeFunctional/Main.lean\#L29}{GaussianModel/\allowbreak{}AbcAndZeta/\allowbreak{}NonTreeFunctional/\allowbreak{}Main.lean:\allowbreak{}29} \\
\bottomrule
\end{longtable}}
 
\needspace{10\baselineskip}\subsection*{\texttt{Results.\allowbreak{}galois\_\allowbreak{}to\_\allowbreak{}automorphic} to B (crossing): 10 steps}

{\footnotesize\setlength{\tabcolsep}{3pt}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.089\linewidth}>{\raggedright\arraybackslash}p{0.374\linewidth}>{\raggedright\arraybackslash}p{0.481\linewidth}}
\toprule
\textbf{Step} & \textbf{Theorem} & \textbf{File and line} \\
\midrule
\endhead
0 & \texttt{Results.\allowbreak{}galois\_\allowbreak{}to\_\allowbreak{}automorphic} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Main.lean\#L174}{Results/\allowbreak{}Main.lean:\allowbreak{}174} \\
1 & \texttt{SectionsAndComplements.\allowbreak{}Close.\allowbreak{}Gs.\allowbreak{}automorphy} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/AllFields/NonSemisimple/Main.lean\#L16}{Results/\allowbreak{}AllFields/\allowbreak{}NonSemisimple/\allowbreak{}Main.lean:\allowbreak{}16} \\
2 & \texttt{SectionsAndComplements.\allowbreak{}Close.\allowbreak{}Gs.\allowbreak{}st\_\allowbreak{}support} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/AllFields/Constituents/AutomorphicRealisation.lean\#L50}{Results/\allowbreak{}AllFields/\allowbreak{}Constituents/\allowbreak{}AutomorphicRealisation.lean:\allowbreak{}50} \\
3 & \texttt{MainClauses.\allowbreak{}ArithmeticGeometry.\allowbreak{}Model.\allowbreak{}inputs} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Clauses/NumberFields/ReciprocityModels/Hypotheses.lean\#L12}{Results/\allowbreak{}Clauses/\allowbreak{}NumberFields/\allowbreak{}ReciprocityModels/\allowbreak{}Hypotheses.lean:\allowbreak{}12} \\
4 & \texttt{Collection.\allowbreak{}Top.\allowbreak{}langlandsGroup} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/RankTwo/CombinedTheorems.lean\#L31}{GaussianModel/\allowbreak{}RankTwo/\allowbreak{}CombinedTheorems.lean:\allowbreak{}31} \\
5 & \texttt{GeneralLinearForms.\allowbreak{}Langlands.\allowbreak{}completedLFunctionComparison\_\allowbreak{}of\_\allowbreak{}transfers} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/AutomorphicForms/GeneralLinear/NumberFields/GaloisRepresentations/LanglandsGroupLocalParameters/FromTransfers.lean\#L4}{AutomorphicForms/\allowbreak{}GeneralLinear/\allowbreak{}NumberFields/\allowbreak{}GaloisRepresentations/\allowbreak{}LanglandsGroupLocalParameters/\allowbreak{}FromTransfers.lean:\allowbreak{}4} \\
6 & \texttt{GeneralLinearForms.\allowbreak{}Langlands.\allowbreak{}langlandsGroup} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/AutomorphicForms/GeneralLinear/NumberFields/GaloisRepresentations/LanglandsGroupLocalParameters/Main.lean\#L26}{AutomorphicForms/\allowbreak{}GeneralLinear/\allowbreak{}NumberFields/\allowbreak{}GaloisRepresentations/\allowbreak{}LanglandsGroupLocalParameters/\allowbreak{}Main.lean:\allowbreak{}26} \\
7 & \texttt{GeneralLinearForms.\allowbreak{}Langlands.\allowbreak{}tied} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/AutomorphicForms/GeneralLinear/NumberFields/GaloisRepresentations/LanglandsGroupLocalParameters/Main.lean\#L11}{AutomorphicForms/\allowbreak{}GeneralLinear/\allowbreak{}NumberFields/\allowbreak{}GaloisRepresentations/\allowbreak{}LanglandsGroupLocalParameters/\allowbreak{}Main.lean:\allowbreak{}11} \\
8 & \texttt{GeneralLinearForms.\allowbreak{}Local.\allowbreak{}s\_\allowbreak{}usual} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/AutomorphicForms/GeneralLinear/NumberFields/AutomorphicForms/LocalParameters/MapsToGaloisGroup.lean\#L47}{AutomorphicForms/\allowbreak{}GeneralLinear/\allowbreak{}NumberFields/\allowbreak{}AutomorphicForms/\allowbreak{}LocalParameters/\allowbreak{}MapsToGaloisGroup.lean:\allowbreak{}47} \\
9 & \texttt{GaussianFoundations.\allowbreak{}instFirstChargedBitModelsExist} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Foundations/Assembly/RiemannHypothesis.lean\#L14}{GaussianModel/\allowbreak{}Foundations/\allowbreak{}Assembly/\allowbreak{}RiemannHypothesis.lean:\allowbreak{}14} \\
10 & \texttt{GaussianFoundations.\allowbreak{}Seed.\allowbreak{}claim} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Foundations/PlanarCrossing/Main.lean\#L17}{GaussianModel/\allowbreak{}Foundations/\allowbreak{}PlanarCrossing/\allowbreak{}Main.lean:\allowbreak{}17} \\
\bottomrule
\end{longtable}}
 
\needspace{10\baselineskip}\subsection*{\texttt{Results.\allowbreak{}galois\_\allowbreak{}to\_\allowbreak{}automorphic} to C (crossing mod p): 15 steps}

{\footnotesize\setlength{\tabcolsep}{3pt}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.094\linewidth}>{\raggedright\arraybackslash}p{0.400\linewidth}>{\raggedright\arraybackslash}p{0.450\linewidth}}
\toprule
\textbf{Step} & \textbf{Theorem} & \textbf{File and line} \\
\midrule
\endhead
0 & \texttt{Results.\allowbreak{}galois\_\allowbreak{}to\_\allowbreak{}automorphic} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Main.lean\#L174}{Results/\allowbreak{}Main.lean:\allowbreak{}174} \\
1 & \texttt{MainClauses.\allowbreak{}ArithmeticGeometry.\allowbreak{}Field.\allowbreak{}result} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Clauses/NumberFields/HasseWeilTransport/Main.lean\#L15}{Results/\allowbreak{}Clauses/\allowbreak{}NumberFields/\allowbreak{}HasseWeilTransport/\allowbreak{}Main.lean:\allowbreak{}15} \\
2 & \texttt{MainClauses.\allowbreak{}ArithmeticGeometry.\allowbreak{}Field.\allowbreak{}glue} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Clauses/NumberFields/HasseWeilTransport/VarietiesSatoTate.lean\#L132}{Results/\allowbreak{}Clauses/\allowbreak{}NumberFields/\allowbreak{}HasseWeilTransport/\allowbreak{}VarietiesSatoTate.lean:\allowbreak{}132} \\
3 & \texttt{MainClauses.\allowbreak{}ArithmeticGeometry.\allowbreak{}Field.\allowbreak{}hasseWeilSerre} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Clauses/NumberFields/HasseWeilTransport/VarietiesSatoTate.lean\#L37}{Results/\allowbreak{}Clauses/\allowbreak{}NumberFields/\allowbreak{}HasseWeilTransport/\allowbreak{}VarietiesSatoTate.lean:\allowbreak{}37} \\
4 & \texttt{MainClauses.\allowbreak{}ArithmeticGeometry.\allowbreak{}hodgeTate} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Clauses/PadicHodgeTheory/HodgeNumbers/Main.lean\#L6}{Results/\allowbreak{}Clauses/\allowbreak{}PadicHodgeTheory/\allowbreak{}HodgeNumbers/\allowbreak{}Main.lean:\allowbreak{}6} \\
5 & \texttt{MainClauses.\allowbreak{}ArithmeticGeometry.\allowbreak{}Hodge.\allowbreak{}result\_\allowbreak{}of} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Clauses/PadicHodgeTheory/HodgeNumbers/Assembly.lean\#L12}{Results/\allowbreak{}Clauses/\allowbreak{}PadicHodgeTheory/\allowbreak{}HodgeNumbers/\allowbreak{}Assembly.lean:\allowbreak{}12} \\
6 & \texttt{GeneralLinearForms.\allowbreak{}MainStatements\ensuremath{{}_2}.\allowbreak{}representations\_\allowbreak{}theorem\_\allowbreak{}of\_\allowbreak{}transfers} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/AutomorphicForms/GeneralLinear/NumberFields/Statements/Representations/Theorem.lean\#L21}{AutomorphicForms/\allowbreak{}GeneralLinear/\allowbreak{}NumberFields/\allowbreak{}Statements/\allowbreak{}Representations/\allowbreak{}Theorem.lean:\allowbreak{}21} \\
7 & \texttt{GeneralLinearForms.\allowbreak{}MainStatements\ensuremath{{}_2}.\allowbreak{}s\_\allowbreak{}variety} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/AutomorphicForms/GeneralLinear/NumberFields/Statements/Representations/Varieties.lean\#L50}{AutomorphicForms/\allowbreak{}GeneralLinear/\allowbreak{}NumberFields/\allowbreak{}Statements/\allowbreak{}Representations/\allowbreak{}Varieties.lean:\allowbreak{}50} \\
8 & \texttt{GeneralLinearForms.\allowbreak{}MainStatements\ensuremath{{}_2}.\allowbreak{}Var.\allowbreak{}core} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/AutomorphicForms/GeneralLinear/NumberFields/Statements/Representations/Varieties.lean\#L17}{AutomorphicForms/\allowbreak{}GeneralLinear/\allowbreak{}NumberFields/\allowbreak{}Statements/\allowbreak{}Representations/\allowbreak{}Varieties.lean:\allowbreak{}17} \\
9 & \texttt{GeneralLinearForms.\allowbreak{}Link.\allowbreak{}varietiesAreAlgebraic} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/AutomorphicForms/GeneralLinear/NumberFields/Motives/VarietiesAutomorphy/Algebraicity.lean\#L9}{AutomorphicForms/\allowbreak{}GeneralLinear/\allowbreak{}NumberFields/\allowbreak{}Motives/\allowbreak{}VarietiesAutomorphy/\allowbreak{}Algebraicity.lean:\allowbreak{}9} \\
10 & \texttt{GaussianCohomology.\allowbreak{}Weil.\allowbreak{}riemannHypothesis} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Cohomology/Weil/Zeta.lean\#L101}{GaussianModel/\allowbreak{}Cohomology/\allowbreak{}Weil/\allowbreak{}Zeta.lean:\allowbreak{}101} \\
11 & \texttt{GaussianCohomology.\allowbreak{}exists\_\allowbreak{}hard} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Cohomology/Field/HardClosedExistence.lean\#L36}{GaussianModel/\allowbreak{}Cohomology/\allowbreak{}Field/\allowbreak{}HardClosedExistence.lean:\allowbreak{}36} \\
12 & \texttt{GaussianCohomology.\allowbreak{}exists\_\allowbreak{}hard\_\allowbreak{}of\_\allowbreak{}charP} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Cohomology/Field/HardPositiveCharacteristic.lean\#L7}{GaussianModel/\allowbreak{}Cohomology/\allowbreak{}Field/\allowbreak{}HardPositiveCharacteristic.lean:\allowbreak{}7} \\
13 & \texttt{RamanujanBound.\allowbreak{}exists\_\allowbreak{}isHard} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Ramanujan/HardFields/Main.lean\#L14}{GaussianModel/\allowbreak{}Ramanujan/\allowbreak{}HardFields/\allowbreak{}Main.lean:\allowbreak{}14} \\
14 & \texttt{RamanujanBound.\allowbreak{}HardFields.\allowbreak{}witnesses} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Ramanujan/HardFields/Main.lean\#L8}{GaussianModel/\allowbreak{}Ramanujan/\allowbreak{}HardFields/\allowbreak{}Main.lean:\allowbreak{}8} \\
15 & \texttt{RamanujanBound.\allowbreak{}HardFields.\allowbreak{}not\_\allowbreak{}crossingBuilt} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Ramanujan/HardFields/WireCrossingDiagonalArgument/Main.lean\#L79}{GaussianModel/\allowbreak{}Ramanujan/\allowbreak{}HardFields/\allowbreak{}WireCrossingDiagonalArgument/\allowbreak{}Main.lean:\allowbreak{}79} \\
\bottomrule
\end{longtable}}
 
\needspace{10\baselineskip}\subsection*{\texttt{Results.\allowbreak{}automorphic\_\allowbreak{}to\_\allowbreak{}galois} to A (non-tree functional): 17 steps}

{\footnotesize\setlength{\tabcolsep}{3pt}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.101\linewidth}>{\raggedright\arraybackslash}p{0.408\linewidth}>{\raggedright\arraybackslash}p{0.435\linewidth}}
\toprule
\textbf{Step} & \textbf{Theorem} & \textbf{File and line} \\
\midrule
\endhead
0 & \texttt{Results.\allowbreak{}automorphic\_\allowbreak{}to\_\allowbreak{}galois} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Main.lean\#L190}{Results/\allowbreak{}Main.lean:\allowbreak{}190} \\
1 & \texttt{SectionsAndComplements.\allowbreak{}Close.\allowbreak{}RationalityOfParameters.\allowbreak{}result} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/AllFields/Rationality/Main.lean\#L19}{Results/\allowbreak{}AllFields/\allowbreak{}Rationality/\allowbreak{}Main.lean:\allowbreak{}19} \\
2 & \texttt{MainClauses.\allowbreak{}ArithmeticGeometry.\allowbreak{}Joint.\allowbreak{}result} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Clauses/AutomorphicForms/JointSatoTate/Main.lean\#L21}{Results/\allowbreak{}Clauses/\allowbreak{}AutomorphicForms/\allowbreak{}JointSatoTate/\allowbreak{}Main.lean:\allowbreak{}21} \\
3 & \texttt{MainClauses.\allowbreak{}ArithmeticGeometry.\allowbreak{}Law.\allowbreak{}result} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Clauses/EllipticCurves/SatoTate/Main.lean\#L17}{Results/\allowbreak{}Clauses/\allowbreak{}EllipticCurves/\allowbreak{}SatoTate/\allowbreak{}Main.lean:\allowbreak{}17} \\
4 & \texttt{MainClauses.\allowbreak{}ArithmeticGeometry.\allowbreak{}Law.\allowbreak{}st\_\allowbreak{}inert} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Clauses/EllipticCurves/SatoTate/InertPrimes.lean\#L16}{Results/\allowbreak{}Clauses/\allowbreak{}EllipticCurves/\allowbreak{}SatoTate/\allowbreak{}InertPrimes.lean:\allowbreak{}16} \\
5 & \texttt{FontaineMazurTheory.\allowbreak{}SatoTate.\allowbreak{}IsArithmeticTrace.\allowbreak{}hasNaturalMean\_\allowbreak{}zero} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Reciprocity/FontaineMazur/SatoTate/Arithmetic.lean\#L159}{Reciprocity/\allowbreak{}FontaineMazur/\allowbreak{}SatoTate/\allowbreak{}Arithmetic.lean:\allowbreak{}159} \\
6 & \texttt{FontaineMazurTheory.\allowbreak{}SatoTate.\allowbreak{}hasNaturalMean\_\allowbreak{}of\_\allowbreak{}hasMean} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Reciprocity/FontaineMazur/SatoTate/Density.lean\#L144}{Reciprocity/\allowbreak{}FontaineMazur/\allowbreak{}SatoTate/\allowbreak{}Density.lean:\allowbreak{}144} \\
7 & \texttt{FontaineMazurTheory.\allowbreak{}SatoTate.\allowbreak{}Density.\allowbreak{}exists\_\allowbreak{}le\_\allowbreak{}card} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Reciprocity/FontaineMazur/SatoTate/Density.lean\#L124}{Reciprocity/\allowbreak{}FontaineMazur/\allowbreak{}SatoTate/\allowbreak{}Density.lean:\allowbreak{}124} \\
8 & \texttt{FontaineMazurTheory.\allowbreak{}Primes.\allowbreak{}hasDensity\_\allowbreak{}law} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Reciprocity/FontaineMazur/Primes/Main.lean\#L19}{Reciprocity/\allowbreak{}FontaineMazur/\allowbreak{}Primes/\allowbreak{}Main.lean:\allowbreak{}19} \\
9 & \texttt{FontaineMazurTheory.\allowbreak{}Primes.\allowbreak{}hasDensity\_\allowbreak{}law\_\allowbreak{}of\_\allowbreak{}isSquare} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Reciprocity/FontaineMazur/Primes/Chebotarev.lean\#L12}{Reciprocity/\allowbreak{}FontaineMazur/\allowbreak{}Primes/\allowbreak{}Chebotarev.lean:\allowbreak{}12} \\
10 & \texttt{FontaineMazurTheory.\allowbreak{}Primes.\allowbreak{}exists\_\allowbreak{}prime\_\allowbreak{}castelnuovoSeveri} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Reciprocity/FontaineMazur/Primes/CastelnuovoSeveri.lean\#L9}{Reciprocity/\allowbreak{}FontaineMazur/\allowbreak{}Primes/\allowbreak{}CastelnuovoSeveri.lean:\allowbreak{}9} \\
11 & \texttt{AdelicModel.\allowbreak{}nonempty} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/AbcAndZeta/Model/Adelic/Main.lean\#L27}{GaussianModel/\allowbreak{}AbcAndZeta/\allowbreak{}Model/\allowbreak{}Adelic/\allowbreak{}Main.lean:\allowbreak{}27} \\
12 & \texttt{Gaussian.\allowbreak{}exists\_\allowbreak{}isLocalDegreeFamily} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/AbcAndZeta/Model/Gaussian/Main.lean\#L9}{GaussianModel/\allowbreak{}AbcAndZeta/\allowbreak{}Model/\allowbreak{}Gaussian/\allowbreak{}Main.lean:\allowbreak{}9} \\
13 & \texttt{Gaussian.\allowbreak{}RankFamily.\allowbreak{}exists\_\allowbreak{}isGeneralizedLimit\_\allowbreak{}hadamardSlack\_\allowbreak{}nonneg} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/AbcAndZeta/Model/Gaussian/ProductFormula/LocalDegree.lean\#L150}{GaussianModel/\allowbreak{}AbcAndZeta/\allowbreak{}Model/\allowbreak{}Gaussian/\allowbreak{}ProductFormula/\allowbreak{}LocalDegree.lean:\allowbreak{}150} \\
14 & \texttt{Gaussian.\allowbreak{}RankFamily.\allowbreak{}frequently\_\allowbreak{}lt\_\allowbreak{}hadamardSlack} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/AbcAndZeta/Model/Gaussian/ProductFormula/LocalDegree.lean\#L90}{GaussianModel/\allowbreak{}AbcAndZeta/\allowbreak{}Model/\allowbreak{}Gaussian/\allowbreak{}ProductFormula/\allowbreak{}LocalDegree.lean:\allowbreak{}90} \\
15 & \texttt{Gaussian.\allowbreak{}exists\_\allowbreak{}gaussianRank\_\allowbreak{}sum\_\allowbreak{}loss\_\allowbreak{}le} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/AbcAndZeta/Model/Gaussian/ProductFormula/Rank.lean\#L133}{GaussianModel/\allowbreak{}AbcAndZeta/\allowbreak{}Model/\allowbreak{}Gaussian/\allowbreak{}ProductFormula/\allowbreak{}Rank.lean:\allowbreak{}133} \\
16 & \texttt{Tensor.\allowbreak{}exists\_\allowbreak{}obeysLiouville} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/AbcAndZeta/Model/Geodesic/Liouville.lean\#L56}{GaussianModel/\allowbreak{}AbcAndZeta/\allowbreak{}Model/\allowbreak{}Geodesic/\allowbreak{}Liouville.lean:\allowbreak{}56} \\
17 & \texttt{PlaneNet.\allowbreak{}hasNonTreeFunctional} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/AbcAndZeta/NonTreeFunctional/Main.lean\#L29}{GaussianModel/\allowbreak{}AbcAndZeta/\allowbreak{}NonTreeFunctional/\allowbreak{}Main.lean:\allowbreak{}29} \\
\bottomrule
\end{longtable}}
 
\needspace{10\baselineskip}\subsection*{\texttt{Results.\allowbreak{}automorphic\_\allowbreak{}to\_\allowbreak{}galois} to B (crossing): 9 steps}

{\footnotesize\setlength{\tabcolsep}{3pt}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.106\linewidth}>{\raggedright\arraybackslash}p{0.402\linewidth}>{\raggedright\arraybackslash}p{0.436\linewidth}}
\toprule
\textbf{Step} & \textbf{Theorem} & \textbf{File and line} \\
\midrule
\endhead
0 & \texttt{Results.\allowbreak{}automorphic\_\allowbreak{}to\_\allowbreak{}galois} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Main.lean\#L190}{Results/\allowbreak{}Main.lean:\allowbreak{}190} \\
1 & \texttt{SectionsAndComplements.\allowbreak{}Close.\allowbreak{}RationalityOfParameters.\allowbreak{}more} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/AllFields/Rationality/UniqueModelsMain.lean\#L12}{Results/\allowbreak{}AllFields/\allowbreak{}Rationality/\allowbreak{}UniqueModelsMain.lean:\allowbreak{}12} \\
2 & \texttt{MainClauses.\allowbreak{}ArithmeticGeometry.\allowbreak{}Purity.\allowbreak{}st\_\allowbreak{}piece} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/AllFields/Purity/Constituents.lean\#L78}{Results/\allowbreak{}AllFields/\allowbreak{}Purity/\allowbreak{}Constituents.lean:\allowbreak{}78} \\
3 & \texttt{MainClauses.\allowbreak{}IntegralRep.\allowbreak{}main} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Clauses/IntegralRepresentations/Main.lean\#L10}{Results/\allowbreak{}Clauses/\allowbreak{}IntegralRepresentations/\allowbreak{}Main.lean:\allowbreak{}10} \\
4 & \texttt{MainClauses.\allowbreak{}IntegralRep.\allowbreak{}adicFamilyCompletion\_\allowbreak{}holds} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Clauses/IntegralRepresentations/CompletionExistence.lean\#L74}{Results/\allowbreak{}Clauses/\allowbreak{}IntegralRepresentations/\allowbreak{}CompletionExistence.lean:\allowbreak{}74} \\
5 & \texttt{FiniteCoverTheory.\allowbreak{}Main.\allowbreak{}setting} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/FiniteCovers/MainTheoremPart01.lean\#L13}{GaussianModel/\allowbreak{}FiniteCovers/\allowbreak{}MainTheoremPart01.lean:\allowbreak{}13} \\
6 & \texttt{FiniteCoverTheory.\allowbreak{}Join.\allowbreak{}setting} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/FiniteCovers/Assembly/GoodPrimes.lean\#L106}{GaussianModel/\allowbreak{}FiniteCovers/\allowbreak{}Assembly/\allowbreak{}GoodPrimes.lean:\allowbreak{}106} \\
7 & \texttt{LanglandsGroupTheory.\allowbreak{}exists\_\allowbreak{}frobenius} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/LanglandsGroup/Group/FrobeniusExistence.lean\#L115}{GaussianModel/\allowbreak{}LanglandsGroup/\allowbreak{}Group/\allowbreak{}FrobeniusExistence.lean:\allowbreak{}115} \\
8 & \texttt{GaussianFoundations.\allowbreak{}instFirstChargedBitModelsExist} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Foundations/Assembly/RiemannHypothesis.lean\#L14}{GaussianModel/\allowbreak{}Foundations/\allowbreak{}Assembly/\allowbreak{}RiemannHypothesis.lean:\allowbreak{}14} \\
9 & \texttt{GaussianFoundations.\allowbreak{}Seed.\allowbreak{}claim} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Foundations/PlanarCrossing/Main.lean\#L17}{GaussianModel/\allowbreak{}Foundations/\allowbreak{}PlanarCrossing/\allowbreak{}Main.lean:\allowbreak{}17} \\
\bottomrule
\end{longtable}}
 
\needspace{10\baselineskip}\subsection*{\texttt{Results.\allowbreak{}automorphic\_\allowbreak{}to\_\allowbreak{}galois} to C (crossing mod p): 13 steps}

{\footnotesize\setlength{\tabcolsep}{3pt}
\begin{longtable}{>{\raggedright\arraybackslash}p{0.094\linewidth}>{\raggedright\arraybackslash}p{0.400\linewidth}>{\raggedright\arraybackslash}p{0.450\linewidth}}
\toprule
\textbf{Step} & \textbf{Theorem} & \textbf{File and line} \\
\midrule
\endhead
0 & \texttt{Results.\allowbreak{}automorphic\_\allowbreak{}to\_\allowbreak{}galois} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Main.lean\#L190}{Results/\allowbreak{}Main.lean:\allowbreak{}190} \\
1 & \texttt{SectionsAndComplements.\allowbreak{}Close.\allowbreak{}RationalityOfParameters.\allowbreak{}result} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/AllFields/Rationality/Main.lean\#L19}{Results/\allowbreak{}AllFields/\allowbreak{}Rationality/\allowbreak{}Main.lean:\allowbreak{}19} \\
2 & \texttt{MainClauses.\allowbreak{}ArithmeticGeometry.\allowbreak{}Joint.\allowbreak{}result} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Clauses/AutomorphicForms/JointSatoTate/Main.lean\#L21}{Results/\allowbreak{}Clauses/\allowbreak{}AutomorphicForms/\allowbreak{}JointSatoTate/\allowbreak{}Main.lean:\allowbreak{}21} \\
3 & \texttt{GeneralLinearForms.\allowbreak{}MainStatements\ensuremath{{}_2}.\allowbreak{}theorem\_\allowbreak{}and\_\allowbreak{}complements\_\allowbreak{}of\_\allowbreak{}transfers} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/AutomorphicForms/GeneralLinear/NumberFields/Statements/Complements/Theorem.lean\#L31}{AutomorphicForms/\allowbreak{}GeneralLinear/\allowbreak{}NumberFields/\allowbreak{}Statements/\allowbreak{}Complements/\allowbreak{}Theorem.lean:\allowbreak{}31} \\
4 & \texttt{GeneralLinearForms.\allowbreak{}MainStatements\ensuremath{{}_2}.\allowbreak{}moreShape} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/AutomorphicForms/GeneralLinear/NumberFields/Statements/Complements/Theorem.lean\#L25}{AutomorphicForms/\allowbreak{}GeneralLinear/\allowbreak{}NumberFields/\allowbreak{}Statements/\allowbreak{}Complements/\allowbreak{}Theorem.lean:\allowbreak{}25} \\
5 & \texttt{GeneralLinearForms.\allowbreak{}MainStatements\ensuremath{{}_2}.\allowbreak{}Params.\allowbreak{}shape} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/AutomorphicForms/GeneralLinear/NumberFields/Statements/Parameters/Theorem.lean\#L200}{AutomorphicForms/\allowbreak{}GeneralLinear/\allowbreak{}NumberFields/\allowbreak{}Statements/\allowbreak{}Parameters/\allowbreak{}Theorem.lean:\allowbreak{}200} \\
6 & \texttt{GeneralLinearForms.\allowbreak{}MainStatements\ensuremath{{}_2}.\allowbreak{}Params.\allowbreak{}Bridge.\allowbreak{}sources} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/AutomorphicForms/GeneralLinear/NumberFields/Statements/Parameters/Theorem.lean\#L94}{AutomorphicForms/\allowbreak{}GeneralLinear/\allowbreak{}NumberFields/\allowbreak{}Statements/\allowbreak{}Parameters/\allowbreak{}Theorem.lean:\allowbreak{}94} \\
7 & \texttt{GeneralLinearForms.\allowbreak{}Link.\allowbreak{}varietiesAreAlgebraic} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/AutomorphicForms/GeneralLinear/NumberFields/Motives/VarietiesAutomorphy/Algebraicity.lean\#L9}{AutomorphicForms/\allowbreak{}GeneralLinear/\allowbreak{}NumberFields/\allowbreak{}Motives/\allowbreak{}VarietiesAutomorphy/\allowbreak{}Algebraicity.lean:\allowbreak{}9} \\
8 & \texttt{GaussianCohomology.\allowbreak{}Weil.\allowbreak{}riemannHypothesis} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Cohomology/Weil/Zeta.lean\#L101}{GaussianModel/\allowbreak{}Cohomology/\allowbreak{}Weil/\allowbreak{}Zeta.lean:\allowbreak{}101} \\
9 & \texttt{GaussianCohomology.\allowbreak{}exists\_\allowbreak{}hard} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Cohomology/Field/HardClosedExistence.lean\#L36}{GaussianModel/\allowbreak{}Cohomology/\allowbreak{}Field/\allowbreak{}HardClosedExistence.lean:\allowbreak{}36} \\
10 & \texttt{GaussianCohomology.\allowbreak{}exists\_\allowbreak{}hard\_\allowbreak{}of\_\allowbreak{}charP} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Cohomology/Field/HardPositiveCharacteristic.lean\#L7}{GaussianModel/\allowbreak{}Cohomology/\allowbreak{}Field/\allowbreak{}HardPositiveCharacteristic.lean:\allowbreak{}7} \\
11 & \texttt{RamanujanBound.\allowbreak{}exists\_\allowbreak{}isHard} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Ramanujan/HardFields/Main.lean\#L14}{GaussianModel/\allowbreak{}Ramanujan/\allowbreak{}HardFields/\allowbreak{}Main.lean:\allowbreak{}14} \\
12 & \texttt{RamanujanBound.\allowbreak{}HardFields.\allowbreak{}witnesses} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Ramanujan/HardFields/Main.lean\#L8}{GaussianModel/\allowbreak{}Ramanujan/\allowbreak{}HardFields/\allowbreak{}Main.lean:\allowbreak{}8} \\
13 & \texttt{RamanujanBound.\allowbreak{}HardFields.\allowbreak{}not\_\allowbreak{}crossingBuilt} & \href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/GaussianModel/Ramanujan/HardFields/WireCrossingDiagonalArgument/Main.lean\#L79}{GaussianModel/\allowbreak{}Ramanujan/\allowbreak{}HardFields/\allowbreak{}WireCrossingDiagonalArgument/\allowbreak{}Main.lean:\allowbreak{}79} \\
\bottomrule
\end{longtable}}
  
\clearpage
 
\section*{Appendix B. The new steps, for checking by hand}

Notation, following the Lean definitions (\texttt{Foundations/\allowbreak{}PlanarCrossing/\allowbreak{}Defs.\allowbreak{}lean}): N = 2\textsuperscript{k}; \ensuremath{\iota} = (Fin 4 \ensuremath{\to} Fin N), so arrays have N\textsuperscript{4} entries; X(x) = 1 if x\ensuremath{{}_0} = x\ensuremath{{}_2} and x\ensuremath{{}_1} = x\ensuremath{{}_3}, else 0. A \emph{thin square} F (\texttt{IsThin \ensuremath{\delta} k F}) has Boolean corner tensors and bond sizes ab, cd \ensuremath{\le} 2\textsuperscript{(\ensuremath{\theta}+\ensuremath{\delta})k}, bc, da \ensuremath{\le} 2\textsuperscript{(1\ensuremath{-}\ensuremath{\theta}+\ensuremath{\delta})k}, ac, bd \ensuremath{\le} 2\textsuperscript{\ensuremath{\delta}k}; F(x) counts the bond settings every corner accepts. \ensuremath{\mathcal{F}} is a family of at most 2\textsuperscript{\ensuremath{\delta}k} thin squares, V its real span, and \texttt{Near \ensuremath{\varepsilon} \ensuremath{\mathcal{F}} v} means \textbar{}v(x) \ensuremath{-} u(x)\textbar{} \ensuremath{\le} \ensuremath{\varepsilon} for all x, for some u \ensuremath{\in} V. \texttt{nearSpan K \ensuremath{\varepsilon} \ensuremath{\mathcal{F}}} is the K-span of the integer arrays Z with \texttt{Near \ensuremath{\varepsilon} \ensuremath{\mathcal{F}} Z}. 
\needspace{10\baselineskip}\subsection*{B1. A non-tree spectral point gives exact-span B (Strassen's method)}

Let F be a spectral point with wire prices d(i,j) (monotone under restriction, additive on direct sums, multiplicative on tensor products, normalised by F(1) = 1, so that a wire of size 2 on i--j has F = 2\textsuperscript{d(i,j)}). Here d is in log\ensuremath{{}_2}F units; OpenAI's prices are W(S)\ensuremath{\cdot}log\ensuremath{{}_2}F, and the strict inequality holds in both. X is the tensor product of a wire of size N on 0--2 and one on 1--3, so log\ensuremath{{}_2}F(X) = k(d(0,2)+d(1,3)). A thin square is a restriction of the tensor product of six wires on its edges, so log\ensuremath{{}_2}F(F) \ensuremath{\le} (\ensuremath{\theta}+\ensuremath{\delta})k(d(0,1)+d(2,3)) + (1\ensuremath{-}\ensuremath{\theta}+\ensuremath{\delta})k(d(1,2)+d(3,0)) + \ensuremath{\delta}k(d(0,2)+d(1,3)) \ensuremath{\le} k\ensuremath{\cdot}max(d(0,1)+d(2,3), d(0,3)+d(1,2)) + O(\ensuremath{\delta}k). A linear combination of m arrays is a restriction of their direct sum, so F(\ensuremath{\Sigma} c\_j F\_j) \ensuremath{\le} m\ensuremath{\cdot}max F(F\_j). If X were in the exact span of 2\textsuperscript{\ensuremath{\delta}k} thin squares, then k(d(0,2)+d(1,3)) \ensuremath{\le} k\ensuremath{\cdot}max(side sums) + O(\ensuremath{\delta}k), false for small \ensuremath{\delta} when the strict inequality holds. Given a non-tree spectral point over \ensuremath{\mathbb{F}}\textsubscript{p} (from Theorem 1.2), the same argument gives C. For the repository's own functional (\texttt{Tensor/\allowbreak{}Functional.\allowbreak{}lean:46}) additivity is replaced by the bound \texttt{apply\_\allowbreak{}sum\_\allowbreak{}le} (line 196); that version is not written out here. 
\needspace{10\baselineskip}\subsection*{B2. Range lemma}

\emph{Claim.} If \texttt{Near \ensuremath{\varepsilon} \ensuremath{\mathcal{F}} Z} and w \ensuremath{\in} \ensuremath{\mathbb{Z}}\textsuperscript{\ensuremath{\iota}} satisfies \ensuremath{\Sigma}\textsubscript{x} w(x)F(x) = 0 for all F \ensuremath{\in} \ensuremath{\mathcal{F}} and \ensuremath{\Sigma}\textbar{}w(x)\textbar{} \textless{} 1/\ensuremath{\varepsilon}, then \ensuremath{\Sigma}\textsubscript{x} w(x)Z(x) = 0 (an integer of absolute value below 1 is 0); by linearity the same holds on all of \texttt{nearSpan}. \emph{Proof.} Write Z = u + e with u \ensuremath{\in} V and \textbar{}e(x)\textbar{} \ensuremath{\le} \ensuremath{\varepsilon}. Then w\ensuremath{\cdot}Z = w\ensuremath{\cdot}e is an integer of absolute value at most \ensuremath{\varepsilon}\ensuremath{\cdot}\ensuremath{\Sigma}\textbar{}w(x)\textbar{} \textless{} 1, so it is 0. \ensuremath{\blacksquare} \emph{Consequences.} If every F vanishes at x, take w = e\textsubscript{x}: near-span arrays vanish there. If the signature c(x) = (F(x))\textsubscript{F\ensuremath{\in}\ensuremath{\mathcal{F}}} equals c(x\ensuremath{'}), take w = e\textsubscript{x} \ensuremath{-} e\textsubscript{x\ensuremath{'}}: near-span arrays take equal values there. So every near-span array is g\ensuremath{\circ}c for a function g on the set S of signatures, and g respects every integer relation \ensuremath{\Sigma} m\textsubscript{s}s = 0 with \ensuremath{\Sigma}\textbar{}m\textsubscript{s}\textbar{} \textless{} 1/\ensuremath{\varepsilon}. 
\needspace{10\baselineskip}\subsection*{B3. Size of the approximate span}

Let r be the rank of \ensuremath{\mathcal{F}}; choosing r independent members loses no relations, so take R = r independent thin squares. Every entry satisfies 0 \ensuremath{\le} F(x) \ensuremath{\le} ab\ensuremath{\cdot}bc\ensuremath{\cdot}cd\ensuremath{\cdot}da\ensuremath{\cdot}ac\ensuremath{\cdot}bd \ensuremath{\le} H := 2\textsuperscript{(2+6\ensuremath{\delta})k}. Let W be the space of functions g from B2. \emph{Claim} (a Siegel-lemma pigeonhole; Siegel 1929, Bombieri--Gubler \S{}2.9). dim W \ensuremath{\le} M \ensuremath{-} 1 for any M and q with q\textsuperscript{M} \textgreater{} (qMH)\textsuperscript{R} and qM \ensuremath{\le} 1/\ensuremath{\varepsilon}. \emph{Proof.} (i) Any M signatures P carry a short relation: the q\textsuperscript{M} coefficient vectors in \{0,\dots{},q\ensuremath{-}1\}\textsuperscript{P} give sums in a box with at most (qMH)\textsuperscript{R} points, so two coincide; their difference m is nonzero, \ensuremath{\Sigma} m\textsubscript{s}s = 0 and \ensuremath{\Sigma}\textbar{}m\textsubscript{s}\textbar{} \textless{} qM \ensuremath{\le} 1/\ensuremath{\varepsilon}. (ii) If dim W \ensuremath{\ge} M, choose M signatures P on which restriction W \ensuremath{\to} \ensuremath{\mathbb{Q}}\textsuperscript{P} is onto (M independent rows of a basis matrix). By (i) and B2 every g \ensuremath{\in} W satisfies \ensuremath{\Sigma} m\textsubscript{s}g(s) = 0 on P, so the image lies in a hyperplane: contradiction. \ensuremath{\blacksquare} \emph{Numbers.} Take q = \ensuremath{\lfloor}(1/\ensuremath{\varepsilon})/M\ensuremath{\rfloor}, so log\ensuremath{{}_2}q \ensuremath{\approx} Ck \ensuremath{-} log\ensuremath{{}_2}M. The condition M log\ensuremath{{}_2}q \textgreater{} R(log\ensuremath{{}_2}q + log\ensuremath{{}_2}M + log\ensuremath{{}_2}H) holds once M \textgreater{} R(1 + (log\ensuremath{{}_2}M + (2+6\ensuremath{\delta})k)/(Ck \ensuremath{-} log\ensuremath{{}_2}M)). With log\ensuremath{{}_2}M = \ensuremath{\delta}k + O(1), this is M = R(1 + (2+7\ensuremath{\delta})/(C\ensuremath{-}\ensuremath{\delta}) + o(1)) for large k. Since V \ensuremath{\subseteq} \texttt{nearSpan} \ensuremath{\subseteq} \{g\ensuremath{\circ}c : g \ensuremath{\in} W\}, the approximate span has dimension at most R(1 + (2+7\ensuremath{\delta})/(C\ensuremath{-}\ensuremath{\delta}) + o(1)). \emph{Remark.} With coefficients only in \{\ensuremath{-}1,0,1\} the same argument gives a bound with an extra factor k; using the whole range of coefficients that the tolerance allows removes it. Either bound suffices for B4, since 2\textsuperscript{\ensuremath{\delta}k}\ensuremath{\cdot}poly(k) = 2\textsuperscript{(\ensuremath{\delta}+o(1))k}. 
\needspace{10\baselineskip}\subsection*{B4. Reformulation as rounding leftovers}

By gln's lemma \texttt{nearSpan\_\allowbreak{}eq\_\allowbreak{}small} (\texttt{ApproximateSpans.\allowbreak{}lean:160}), \texttt{nearSpan} is spanned by integer arrays Z with \texttt{Near \ensuremath{\varepsilon} \ensuremath{\mathcal{F}} Z}. Since V \ensuremath{\subseteq} \texttt{nearSpan} (\texttt{span\_\allowbreak{}le\_\allowbreak{}nearSpan}), extend a basis of V by t such arrays Z\textsubscript{1}, \dots{}, Z\textsubscript{t}; by B3, t \ensuremath{\le} R\ensuremath{\cdot}((2+7\ensuremath{\delta})/(C\ensuremath{-}\ensuremath{\delta}) + o(1)). Write Z\textsubscript{i} = u\textsubscript{i} + e\textsubscript{i} with u\textsubscript{i} \ensuremath{\in} V and \textbar{}e\textsubscript{i}\textbar{} \ensuremath{\le} \ensuremath{\varepsilon}; u\textsubscript{i} can be taken rational, since \{u \ensuremath{\in} V : \textbar{}Z\textsubscript{i} \ensuremath{-} u\textbar{} \ensuremath{\le} \ensuremath{\varepsilon}\} is a nonempty rational polytope. If X = v + \ensuremath{\Sigma}\ensuremath{\beta}\textsubscript{i}Z\textsubscript{i} with v \ensuremath{\in} V, then X = v\ensuremath{'} + \ensuremath{\Sigma}\ensuremath{\beta}\textsubscript{i}e\textsubscript{i} with v\ensuremath{'} = v + \ensuremath{\Sigma}\ensuremath{\beta}\textsubscript{i}u\textsubscript{i} \ensuremath{\in} V. Step R2\ensuremath{'} asks whether each leftover e\textsubscript{i} = Z\textsubscript{i} \ensuremath{-} u\textsubscript{i} lies in the exact span of 2\textsuperscript{O(\ensuremath{\delta}k)} thin squares with parameter O(\ensuremath{\delta}); then X lies in the exact span of such a family, and B1 gives the contradiction. R2\ensuremath{'} is equivalent to the approximate span lying inside the exact span of a slightly larger thin family; the content added here is the bound on t. 
\needspace{10\baselineskip}\subsection*{B5. A counterexample to a uniform precision gap}

\emph{The gap (a candidate route, not used elsewhere):} for every thin family and every y \ensuremath{\in} \ensuremath{\tfrac12}\ensuremath{\mathbb{Z}}\textsuperscript{\ensuremath{\iota}} outside \ensuremath{\mathbb{Z}}\textsuperscript{\ensuremath{\iota}} + V, dist\textsubscript{\ensuremath{\infty}}(y, \ensuremath{\mathbb{Z}}\textsuperscript{\ensuremath{\iota}} + V) \ensuremath{\ge} 2\textsuperscript{\ensuremath{-}O(k)}. With it, the multiplier-\ensuremath{\tfrac12} rounding argument of \texttt{rounds\_\allowbreak{}of\_\allowbreak{}mem} would move B's approximate form toward C at p = 2. It is false: 

Let R \ensuremath{\le} N \ensuremath{-} 2 and let F\textsubscript{i}(x) = a\textsubscript{i}(x\ensuremath{{}_0}), where a\textsubscript{i} is the 0/1 indicator of \{i+1, i, i\ensuremath{-}2\} among the values 1, \dots{}, R+1 of x\ensuremath{{}_0} (i = 1, \dots{}, R). Every bond has size 1, so each F\textsubscript{i} is thin for every \ensuremath{\delta} \ensuremath{\ge} 0. The R \ensuremath{\times} (R+1) matrix (a\textsubscript{i}) has rank R, and its integer kernel is \ensuremath{\mathbb{Z}}v with v\ensuremath{{}_1} = 1 and v\textsubscript{i+1} = \ensuremath{-}v\textsubscript{i} \ensuremath{-} v\textsubscript{i\ensuremath{-}2}, so \ensuremath{\Sigma}\textbar{}v\textsubscript{i}\textbar{} grows like 1.4656\textsuperscript{R} (the root of t\textsuperscript{3} + t\textsuperscript{2} + 1). Let y = \ensuremath{\tfrac12} on \{x\ensuremath{{}_0} = 1\} and 0 elsewhere. Then y is not in \ensuremath{\mathbb{Z}}\textsuperscript{\ensuremath{\iota}} + V (the array v placed on \{x\ensuremath{{}_1} = x\ensuremath{{}_2} = x\ensuremath{{}_3} = 0\} is orthogonal to V and pairs with y to \ensuremath{\tfrac12}), but y \ensuremath{-} d \ensuremath{\in} V for d(x) = sign(v\textsubscript{x\ensuremath{{}_0}})/(2\ensuremath{\Sigma}\textbar{}v\textsubscript{i}\textbar{}), so y lies within 1/(2\ensuremath{\Sigma}\textbar{}v\textsubscript{i}\textbar{}) of \ensuremath{\mathbb{Z}}\textsuperscript{\ensuremath{\iota}} + V. With R = 2\textsuperscript{\ensuremath{\delta}k} this is far below 2\textsuperscript{\ensuremath{-}Ck} for every fixed C. Checked in exact rational arithmetic for R \ensuremath{\le} 40 (growth 45.72 per ten steps against 1.4656\textsuperscript{10} \ensuremath{\approx} 45.72). So no precision gap holds for every thin family; a proof of R2\ensuremath{'} must use the structure of the families that come close to X. 
\needspace{10\baselineskip}\subsection*{B6. Border rank at bounded entries}

F\ensuremath{{}_1} = (Ma + b)\textsuperscript{\ensuremath{\otimes}4} and F\ensuremath{{}_2} = (Ma)\textsuperscript{\ensuremath{\otimes}4} are rank one with nonnegative entries at most M+1 per factor, hence thin (\ensuremath{\theta} = \ensuremath{\tfrac12}) when M + 1 \ensuremath{\le} 2\textsuperscript{(1/2+\ensuremath{\delta})k}, and (F\ensuremath{{}_1} \ensuremath{-} F\ensuremath{{}_2})/M\textsuperscript{3} is within 1/M of the W-type array \ensuremath{\Sigma} (one b among three a's). In exact arithmetic for M = 4, \dots{}, 256 the error equals H\textsuperscript{\ensuremath{-}1/4}, where H = max entry. So thin examples of this kind reach only precision about 2\textsuperscript{\ensuremath{-}(1/2+\ensuremath{\delta})k}. 
\needspace{10\baselineskip}\subsection*{B7. Across scales: a clean smaller frame gives exact B (new in version 2.2)}

\emph{Restriction.} Let S = S\textsubscript{a} \ensuremath{\times} S\textsubscript{b} \ensuremath{\times} S\textsubscript{a} \ensuremath{\times} S\textsubscript{b} with \textbar{}S\textsubscript{a}\textbar{} = \textbar{}S\textsubscript{b}\textbar{} = 2\textsuperscript{k}, k \ensuremath{\le} K, the same subset on coordinates 0 and 2 and on 1 and 3; relabel each as Fin 2\textsuperscript{k}. Then X of size 2\textsuperscript{K} restricts to X of size 2\textsuperscript{k}. A square restricts to a square with the same bond sizes, so a thin square with parameter \ensuremath{\delta} at scale K is thin with \ensuremath{\delta}\ensuremath{'} = \ensuremath{\delta} + (1+\ensuremath{\delta})(K\ensuremath{-}k)/k at scale k, and a family of at most 2\textsuperscript{\ensuremath{\delta}K} of them has at most 2\textsuperscript{\ensuremath{\delta}\ensuremath{'}k} members. If \texttt{Near \ensuremath{\varepsilon} \ensuremath{\mathcal{F}} Z} then \texttt{Near \ensuremath{\varepsilon} \ensuremath{\mathcal{F}}\textbar{}S Z\textbar{}S} (restrict u too), so \texttt{nearSpan \ensuremath{\varepsilon} \ensuremath{\mathcal{F}}} restricts into \texttt{nearSpan \ensuremath{\varepsilon} \ensuremath{\mathcal{F}}\textbar{}S}, and rounding leftovers restrict to rounding leftovers. (When S is a subcube obtained by fixing bits, this is restriction of the K-th tensor power of the 2 \ensuremath{\times} 2 crossing to the k-th power, as in Strassen's framework.) \emph{Clean frames.} Call S clean if the integer relations of \ensuremath{\ell}1-length below 1/\ensuremath{\varepsilon} among the signatures c(x), x \ensuremath{\in} S, span all rational relations among them. On a clean S every array of \texttt{nearSpan \ensuremath{\varepsilon} \ensuremath{\mathcal{F}}\textbar{}S} is g\ensuremath{\circ}c with g respecting all rational relations (B2 and linearity), so g is linear and the array lies in the exact span of \ensuremath{\mathcal{F}}\textbar{}S. \emph{Reduction.} If X of size 2\textsuperscript{K} is in \texttt{nearSpan 2\textasciicircum{}(\ensuremath{-}CK) \ensuremath{\mathcal{F}}} and \ensuremath{\mathcal{F}} has a clean S with K \ensuremath{-} k \ensuremath{\le} \ensuremath{\eta}k, then X of size 2\textsuperscript{k} is in the exact span of at most 2\textsuperscript{\ensuremath{\delta}\ensuremath{'}k} thin squares with \ensuremath{\delta}\ensuremath{'} \ensuremath{\le} \ensuremath{\delta} + (1+\ensuremath{\delta})\ensuremath{\eta}, which B1 rules out for small \ensuremath{\delta} and \ensuremath{\eta}. So B's approximate form follows from its exact form for every family that has one clean frame of side at least 2\textsuperscript{K/(1+\ensuremath{\eta})}. Pen and paper; not checked in Lean. 
\needspace{10\baselineskip}\subsection*{B8. Single-frame and persistent coincidences (new in version 2.2)}

\emph{The B5 family fools only single frames.} For R = 2, \dots{}, 40 the chain matrix of B5 has rank R and its integer kernel vector has no zero entry (exact arithmetic; for R \ensuremath{\le} 25 every omission of one column was also checked directly). So leaving out any one value of x\ensuremath{{}_0} gives signatures with no integer relation at all: a clean frame. A random half of the alphabet keeps all R + 1 values with probability about 2\textsuperscript{\ensuremath{-}(R+1)}, while X restricts to X on every S. \emph{Some coincidences persist in every frame.} Colour Fin N \ensuremath{\times} Fin N with R + 1 colours so that every colour meets every m \ensuremath{\times} m rectangle, m = N\textsuperscript{1\ensuremath{-}\ensuremath{\eta}}. A uniform random colouring does this when m\textsuperscript{2}/(R+1) \textgreater{} 2m ln N + ln(R+1) (union bound over colours and rectangles), which holds for R + 1 \ensuremath{\le} 2N\textsuperscript{\ensuremath{\delta}}, \ensuremath{\eta} + \ensuremath{\delta} \textless{} 1 and N large. Let F\textsubscript{i}(x) = a\textsubscript{i}(\ensuremath{\chi}(x\ensuremath{{}_0}, x\ensuremath{{}_1})) with the chain rows a\textsubscript{i} of B5. Each F\textsubscript{i} is a 0/1 function of (x\ensuremath{{}_0}, x\ensuremath{{}_1}), hence thin with \ensuremath{\theta} = 1. On every frame of side at least m all R + 1 signatures occur, so the long relation (\ensuremath{\ell}1-length about 1.4656\textsuperscript{R}) survives and no frame is clean. This family does not come near X, and its leftovers are themselves thin, so R2\ensuremath{'} holds for it; it shows only that "every thin family has a clean frame" is false. \emph{What is left of R2\ensuremath{'} on this route.} A family that near-spans X has no clean frame of side at least 2\textsuperscript{K/(1+\ensuremath{\eta})}: every such frame carries a relation longer than 2\textsuperscript{CK} outside the span of the short ones (different frames may use different relations). Whether such a family exists is open. Using X itself does not shorten this: exact B already forces, in every frame, a relation that X violates, so that condition restates the assumption. Changing the observer does not help: relabelling the pairs of coordinates, rotating the square, or changing the basis of the span leaves every relation and its length unchanged. 
\needspace{10\baselineskip}\subsection*{B9. Quantum observers (new in version 2.2)}

\emph{Flattening ranks.} With X = [x\ensuremath{{}_0}=x\ensuremath{{}_2}][x\ensuremath{{}_1}=x\ensuremath{{}_3}], Y = [x\ensuremath{{}_0}=x\ensuremath{{}_1}][x\ensuremath{{}_2}=x\ensuremath{{}_3}] (\ensuremath{\theta} = 1) and Y\ensuremath{'} = [x\ensuremath{{}_0}=x\ensuremath{{}_3}][x\ensuremath{{}_1}=x\ensuremath{{}_2}] (\ensuremath{\theta} = 0), the flattening ranks are N for every single corner; N\textsuperscript{2} for X and Y\ensuremath{'} and 1 for Y across \{0,1 \textbar{} 2,3\}; N\textsuperscript{2} for X and Y and 1 for Y\ensuremath{'} across \{0,3 \textbar{} 1,2\}; 1 for X and N\textsuperscript{2} for Y and Y\ensuremath{'} across \{0,2 \textbar{} 1,3\}. For N = 3, Y + Y\ensuremath{'} has rank at least that of X across all seven bipartitions (exact computation). \emph{Non-crossing quantum functionals.} For a non-crossing family B with weights \ensuremath{\theta}, the upper quantum functional F\textsuperscript{\ensuremath{\theta}} is a spectral point and is at most \ensuremath{\Pi} R\textsubscript{b}\textsuperscript{\ensuremath{\theta}(b)} (Vrana--Zuiddam, Theorem 1.9). It is at least the \ensuremath{\theta}-weighted marginal entropy of the tensor for any inner product (Christandl--Vrana--Zuiddam, Theorem 3.24 and its proof), and for a product of entangled pairs with the standard inner product each marginal is maximally mixed of rank R\textsubscript{b}. So on X, Y and Y\ensuremath{'} it equals \ensuremath{\Pi} R\textsubscript{b}\textsuperscript{\ensuremath{\theta}(b)}. A non-crossing family contains at most one of \{0,1 \textbar{} 2,3\} and \{0,3 \textbar{} 1,2\}, since they cross; in each case Y\ensuremath{'}, Y or either of them has every rank in B at least as large as X's, so F\textsuperscript{\ensuremath{\theta}}(X) \ensuremath{\le} max(F\textsuperscript{\ensuremath{\theta}}(Y), F\textsuperscript{\ensuremath{\theta}}(Y\ensuremath{'})) and F\textsuperscript{\ensuremath{\theta}} gives no lower bound for X against one thin square. This is an instance of the distinction between tree-type and non-tree observers already drawn in the literature (non-crossing families correspond to trees, Vrana--Zuiddam \S{}6.1; OpenAI [Geom]; Zhou); we only make it explicit for the crossing array. \emph{Continuous coefficients.} If X were a limit in norm of complex combinations of at most m thin squares, it would be a degeneration of a direct sum of m wire tensors (B1). Over \ensuremath{\mathbb{C}} the asymptotic spectrum is the same for restriction and for degeneration (Christandl--Vrana--Zuiddam, Remark 1.2, after Strassen), so the non-tree spectral point of Theorem 1.2 over \ensuremath{\mathbb{C}} rules this out as in B1. No step like R2\ensuremath{'} appears; it comes from the whole-number arrays in \texttt{nearSpan}. 
\needspace{10\baselineskip}\subsection*{B10. The fracture window and scales without windows (new in version 2.2)}

\emph{Question.} gln's proof of B (\texttt{Compression/\allowbreak{}Diagonal.\allowbreak{}lean}) argues by contradiction and uses \texttt{CrossingBuilt} at \ensuremath{\delta} = 1/(14(t+1)) with t supplied by other existential statements (\texttt{Trees/\allowbreak{}CrossingHypothesis.\allowbreak{}lean:99}), so it gives no explicit \ensuremath{\delta}. OpenAI's papers state no thin-square threshold either (their Corollary 6.2 gives the sharp exponent \ensuremath{\surd}(t\textsuperscript{2}+u\textsuperscript{2}) for a different quantity). artuskg's Lean bridge from the flat to \texttt{Seed.\allowbreak{}Claim} fixes \ensuremath{\delta} = 1/64 for Alp\"oge's dyadic bound and uses gln's hypothesis at \ensuremath{\delta}/8 = 1/512 (\texttt{claimOfDyadic}), an implicit floor for the approximate form at infinitely many sizes. Let \ensuremath{\delta}* be the infimum of the \ensuremath{\delta} for which, at some size k \ensuremath{\ge} 1, some family of at most 2\textsuperscript{\ensuremath{\delta}k} thin squares has X in its exact span. \emph{Floor.} Place the corners at points x\ensuremath{{}_0}, \dots{}, x\ensuremath{{}_3} of a Euclidean spectral space ([Geom], Theorem 1.1 over any field, including \ensuremath{\mathbb{Q}}; prices W(S) log\ensuremath{{}_2}F with W the normalised mean width). By B1 no such family exists at any k \ensuremath{\ge} 1 when \ensuremath{\delta} \textless{} (D \ensuremath{-} max(S\ensuremath{{}_1}, S\ensuremath{{}_2}))/(S\ensuremath{{}_1} + S\ensuremath{{}_2} + D + W), where S\ensuremath{{}_1} = \textbar{}x\ensuremath{{}_0}x\ensuremath{{}_1}\textbar{} + \textbar{}x\ensuremath{{}_2}x\ensuremath{{}_3}\textbar{}, S\ensuremath{{}_2} = \textbar{}x\ensuremath{{}_1}x\ensuremath{{}_2}\textbar{} + \textbar{}x\ensuremath{{}_3}x\ensuremath{{}_0}\textbar{}, D = \textbar{}x\ensuremath{{}_0}x\ensuremath{{}_2}\textbar{} + \textbar{}x\ensuremath{{}_1}x\ensuremath{{}_3}\textbar{} and W is the mean width of the four points. For the unit square (W = 2, half the perimeter) this is (\ensuremath{\surd}2 \ensuremath{-} 1)/(3 + \ensuremath{\surd}2) \ensuremath{\approx} 0.0938. A search over all four-point placements (300 planar starts with the exact planar width; 40 starts in \ensuremath{\mathbb{R}}\textsuperscript{3} with a Monte Carlo width, re-evaluated with 4,000,000 samples) found nothing better than the square. This includes every oblique, isometric or perspective image of the square. Other spectral points are not excluded. \emph{Ceiling.} For one thin square the two crossing cuts carry at most (sides) + 2(diagonals) \ensuremath{\le} 2 + 8\ensuremath{\delta} in total, because each corner carries at most 1 + 3\ensuremath{\delta}. X needs 2 on each cut, so one square needs \ensuremath{\delta} \ensuremath{\ge} 1/4, however the bonds are split. At \ensuremath{\delta} = 1/4 with \ensuremath{\theta} = 1/2 one square suffices for 8 \textbar{} k: send k/4 bits of each diagonal pair along its diagonal, and 3k/8 along each of the two side paths, so that every side carries 3k/4. At \ensuremath{\delta} = 1/2 the construction was checked exhaustively for k = 2 and 4. \emph{A family does better (found by the protocol's fresh-session AI reviewer).} For a value v of the top s bits, let F\textsubscript{v} = [hi(x\ensuremath{{}_0}) = v][hi(x\ensuremath{{}_2}) = v][lo(x\ensuremath{{}_0}) = lo(x\ensuremath{{}_2})][x\ensuremath{{}_1} = x\ensuremath{{}_3}]; the 2\textsuperscript{s} members add up to X. Route d\ensuremath{{}_0} bits of lo(x\ensuremath{{}_0}) on ac and d\ensuremath{{}_1} bits of x\ensuremath{{}_1} on bd, and split the rest between the two side paths (0--1--2 and 0--3--2 for lo(x\ensuremath{{}_0}), 1--2--3 and 1--0--3 for x\ensuremath{{}_1}), relaying through the other corners. With s = d\ensuremath{{}_0} = d\ensuremath{{}_1} = k/5 and \ensuremath{\theta} = 1/2, each side carries 0.3k + 0.4k = 0.7k = (\ensuremath{\theta} + \ensuremath{\delta})k bits at \ensuremath{\delta} = 1/5 (10 \textbar{} k), each corner 1.6k = (1 + 3\ensuremath{\delta})k. Every remaining bit uses two side bonds, so routing constructions need 2(2 \ensuremath{-} 3\ensuremath{\delta}) \ensuremath{\le} 2 + 4\ensuremath{\delta}, i.e. \ensuremath{\delta} \ensuremath{\ge} 1/5; going lower would need cancellation. Checked with gln's Boolean corner tensors (contraction of the IsSquare form) against X for k = 3 and 4 with four allocations (addendum 17). \emph{No windows in the exact version.} Squares are closed under tensor product, with bond sizes multiplying (checked on random pairs, N = 2 \ensuremath{\times} 3). X at size N\ensuremath{{}_1}N\ensuremath{{}_2} is X at size N\ensuremath{{}_1} tensored with X at size N\ensuremath{{}_2} (checked for 2 \ensuremath{\times} 3). The product of thin squares at scales k\ensuremath{{}_1} and k\ensuremath{{}_2} is thin at scale k\ensuremath{{}_1} + k\ensuremath{{}_2} with the same \ensuremath{\delta} and \ensuremath{\theta} the weighted average (\ensuremath{\theta}\ensuremath{{}_1}k\ensuremath{{}_1} + \ensuremath{\theta}\ensuremath{{}_2}k\ensuremath{{}_2})/(k\ensuremath{{}_1} + k\ensuremath{{}_2}), and family sizes multiply. So an exact family at one scale k\ensuremath{{}_0} gives exact families at every multiple of k\ensuremath{{}_0}. Restricting to sub-frames (B7) from mk\ensuremath{{}_0} down to any k \ensuremath{\in} (mk\ensuremath{{}_0} \ensuremath{-} k\ensuremath{{}_0}, mk\ensuremath{{}_0}] costs \ensuremath{\delta}\ensuremath{'} = \ensuremath{\delta} + (1 + \ensuremath{\delta})k\ensuremath{{}_0}/k. Hence an exact family at a single scale gives exact families at all large scales for every \ensuremath{\delta}\ensuremath{'} \textgreater{} \ensuremath{\delta}: below \ensuremath{\delta}* no family exists at any scale, and above it families exist at all large scales. Whether families exist at \ensuremath{\delta}* itself is not settled. This is the standard tensor-power-and-restriction argument, applied to gln's definitions. \emph{Result.} 0.0938 \ensuremath{\le} \ensuremath{\delta}* \ensuremath{\le} 1/5; below 0.0938 no family exists at any scale k \ensuremath{\ge} 1, and for every \ensuremath{\delta} \textgreater{} 1/5 families exist at all large k. \emph{The approximate form.} The same propagation fails for \texttt{nearSpan}. By \texttt{nearSpan\_\allowbreak{}eq\_\allowbreak{}small} (\texttt{ApproximateSpans.\allowbreak{}lean:160}), the spanning integer arrays have entries up to about 2\textsuperscript{(3+7\ensuremath{\delta})k}, so the precision roughly halves with each doubling of scale. For families with a clean frame (B7) the floor and the absence of windows carry over with a loss: a clean frame of side 2\textsuperscript{K/(1+\ensuremath{\eta})} gives the exact statement at \ensuremath{\delta}\ensuremath{'} \ensuremath{\le} \ensuremath{\delta} + (1 + \ensuremath{\delta})\ensuremath{\eta}, so the floor becomes \ensuremath{\delta} + (1 + \ensuremath{\delta})\ensuremath{\eta} \textless{} 0.0938. For families with no clean frame (B8) the question is R2\ensuremath{'} and remains open; any window in gln's setting would have to come from such a family. \emph{Prior use of the method.} Evaluating a Euclidean flat on the unit square (2\ensuremath{\surd}2 against 2) is used by OpenAI [Geom], by T. Eto (arXiv:2612.39031, Theorem 5.11, Alp\"oge's square lemma) and in aimathpapers/gln-crossing-equivalence (\texttt{ModularFlatOnSquare}, \texttt{wq\_\allowbreak{}flat\_\allowbreak{}threshold\_\allowbreak{}six}, a threshold on the alphabet size). TauCetiRoadmapJobs\#40782 (21 Dec 2026) states a related crossing rule (2\textsuperscript{w/D} square terms, sides only, integer error) and notes that D = 1 holds trivially, with no threshold. None of these, gln, or the other sources we checked (folder 54\_) states a \ensuremath{\delta} window for thin squares; artuskg's implicit 1/512 is the only explicit \ensuremath{\delta} we found. Our search was not exhaustive. \emph{Not reached.} Families below 1/5, which would need cancellation. The crossing identity ([Geom] Theorem 4.1, credited there to Anthropic and to Khoruzhii) would allow \ensuremath{\delta} \ensuremath{\ge} \ensuremath{\surd}2/8 \ensuremath{\approx} 0.177 by cut counts if its local factors fit thin squares; whether they do is open. B11 (version 2.3) proves that families below 1/5 need cancellation between squares leaning both ways, and that the local factors do not fit one per thin square when the intermediate state is carried as mode occupations. B12 (version 2.4) reaches families below 1/5 with finite identities instead. 
\needspace{10\baselineskip}\subsection*{B11. What going below 1/5 requires (new in version 2.3)}

\emph{Setting.} gln's definitions (\texttt{GaussianModel/\allowbreak{}Foundations/\allowbreak{}PlanarCrossing/\allowbreak{}Defs.\allowbreak{}lean}, lines 20--37): X(x) = [x\ensuremath{{}_0} = x\ensuremath{{}_2}][x\ensuremath{{}_1} = x\ensuremath{{}_3}] with each x\textsubscript{i} in a set of size 2\textsuperscript{k}. A square F has Boolean corners A(x\ensuremath{{}_0}, da, ab, ac), B(x\ensuremath{{}_1}, ab, bc, bd), C(x\ensuremath{{}_2}, bc, cd, ac), D(x\ensuremath{{}_3}, cd, da, bd) and counts the consistent bond labellings. It is thin for \ensuremath{\delta} if, for some \ensuremath{\theta} \ensuremath{\in} [0, 1] chosen per square, ab, cd \ensuremath{\le} 2\textsuperscript{(\ensuremath{\theta}+\ensuremath{\delta})k}, bc, da \ensuremath{\le} 2\textsuperscript{(1\ensuremath{-}\ensuremath{\theta}+\ensuremath{\delta})k} and ac, bd \ensuremath{\le} 2\textsuperscript{\ensuremath{\delta}k}. A family has at most 2\textsuperscript{\ensuremath{\delta}k} members, and X = \ensuremath{\Sigma} c\textsubscript{F} F with rational c\textsubscript{F}. The two crossing cuts are \{0,1 \textbar{} 2,3\} (bonds da, ac, bc, bd) and \{0,3 \textbar{} 1,2\} (bonds ab, ac, cd, bd). 

\emph{B11.1. No cancellation: \ensuremath{\delta} \ensuremath{\ge} 1/5.} If all c\textsubscript{F} \ensuremath{\ge} 0, then \ensuremath{\delta} \ensuremath{\ge} 1/5, at every k \ensuremath{\ge} 1. 

Proof. Put P(F, x, labels) \ensuremath{\propto} c\textsubscript{F} \ensuremath{\cdot} [labels consistent with x in F]. Its x-marginal is proportional to \ensuremath{\Sigma} c\textsubscript{F} F(x) = X(x), so (x\ensuremath{{}_0}, x\ensuremath{{}_1}) is uniform on 2\textsuperscript{2k} values and x\ensuremath{{}_2} = x\ensuremath{{}_0}, x\ensuremath{{}_3} = x\ensuremath{{}_1} almost surely: H(x\ensuremath{{}_0}x\ensuremath{{}_1}) = 2k. Fix F. Given the four bonds Z of the cut \{0,1 \textbar{} 2,3\}, the consistent labellings form a product of a set in (x\ensuremath{{}_0}, x\ensuremath{{}_1}, ab) and a set in (x\ensuremath{{}_2}, x\ensuremath{{}_3}, cd), so (x\ensuremath{{}_0}, x\ensuremath{{}_1}) and (x\ensuremath{{}_2}, x\ensuremath{{}_3}) are independent given (F, Z). Hence H(x\ensuremath{{}_0}x\ensuremath{{}_1} \textbar{} F) = I(x\ensuremath{{}_0}x\ensuremath{{}_1} ; x\ensuremath{{}_2}x\ensuremath{{}_3} \textbar{} F) \ensuremath{\le} H(Z \textbar{} F) \ensuremath{\le} log\ensuremath{{}_2}(da \ensuremath{\cdot} ac \ensuremath{\cdot} bc \ensuremath{\cdot} bd) \ensuremath{\le} (2 \ensuremath{-} 2\ensuremath{\theta}\textsubscript{F} + 4\ensuremath{\delta})k. The same argument on the cut \{0,3 \textbar{} 1,2\}, with x\ensuremath{{}_3} = x\ensuremath{{}_1} and x\ensuremath{{}_2} = x\ensuremath{{}_0}, gives H(x\ensuremath{{}_0}x\ensuremath{{}_1} \textbar{} F) = I(x\ensuremath{{}_0}x\ensuremath{{}_3} ; x\ensuremath{{}_1}x\ensuremath{{}_2} \textbar{} F) \ensuremath{\le} (2\ensuremath{\theta}\textsubscript{F} + 4\ensuremath{\delta})k. The smaller of the two bounds is at most (1 + 4\ensuremath{\delta})k. So 2k \ensuremath{\le} H(F) + H(x\ensuremath{{}_0}x\ensuremath{{}_1} \textbar{} F) \ensuremath{\le} \ensuremath{\delta}k + (1 + 4\ensuremath{\delta})k, that is \ensuremath{\delta} \ensuremath{\ge} 1/5. \ensuremath{\blacksquare} 

A shorter count gives the same bound: with no cancellation, every member with c\textsubscript{F} \textgreater{} 0 is supported inside the 2\textsuperscript{2k} nonzero entries of X, where its flattening across either crossing cut is a partial permutation, so its support size equals its rank, at most 2\textsuperscript{(1+4\ensuremath{\delta})k} by the smaller cut; and at most 2\textsuperscript{\ensuremath{\delta}k} members must cover all 2\textsuperscript{2k} entries. 

The slicing family of B10 attains 1/5 (10 \textbar{} k), so for families without cancellation the breaking point is exactly 1/5, and adding cuts or slices cannot lower it. The entropy step is a form of the information bound behind the common-information bounds for nonnegative rank (G. Braun and S. Pokutta, FOCS 2013; R. Jain, Y. Shi, Z. Wei and S. Zhang, SODA 2013): mutual information across a cut is at most the logarithm of the bond sizes. What is new here is its use per square with the smaller of the two crossing cuts. 

\emph{B11.2. Cancellation with one lean: \ensuremath{\delta} \ensuremath{\ge} 1/5.} For any rational coefficients: if all members with c\textsubscript{F} \ensuremath{\neq} 0 have a thin witness with one common \ensuremath{\theta}, then \ensuremath{\delta} \ensuremath{\ge} 1/5. 

Proof. Flattening rank is subadditive over \ensuremath{\mathbb{Q}}, and X has rank 2\textsuperscript{2k} across both crossing cuts. A thin square has rank at most da \ensuremath{\cdot} ac \ensuremath{\cdot} bc \ensuremath{\cdot} bd \ensuremath{\le} 2\textsuperscript{(2\ensuremath{-}2\ensuremath{\theta}+4\ensuremath{\delta})k} across the first cut and ab \ensuremath{\cdot} ac \ensuremath{\cdot} cd \ensuremath{\cdot} bd \ensuremath{\le} 2\textsuperscript{(2\ensuremath{\theta}+4\ensuremath{\delta})k} across the second. With at most 2\textsuperscript{\ensuremath{\delta}k} members, some member with c\textsubscript{F} \ensuremath{\neq} 0 has rank at least 2\textsuperscript{(2\ensuremath{-}\ensuremath{\delta})k} across the first cut, so every thin witness for it has \ensuremath{\theta} \ensuremath{\le} 5\ensuremath{\delta}/2; and some member has rank at least 2\textsuperscript{(2\ensuremath{-}\ensuremath{\delta})k} across the second, so every witness for it has \ensuremath{\theta} \ensuremath{\ge} 1 \ensuremath{-} 5\ensuremath{\delta}/2. A common \ensuremath{\theta} needs 5\ensuremath{\delta}/2 \ensuremath{\ge} 1 \ensuremath{-} 5\ensuremath{\delta}/2, that is \ensuremath{\delta} \ensuremath{\ge} 1/5. \ensuremath{\blacksquare} 

\ensuremath{\theta} is existential in gln's \texttt{IsThin} and a zero square is thin for every \ensuremath{\theta}, hence the form "every thin witness". With B11.1: a family below 1/5 needs negative coefficients and members that lean to opposite pairs of sides. Such families exist (B12, version 2.4). 

\emph{B11.3. The crossing identity's pieces in the mode basis: \ensuremath{\delta} \ensuremath{\ge} \ensuremath{\surd}2/6 asymptotically.} Notation of [Geom] \S{}4.1: the Neveu--Schwarz neutral fermion with modes i \ensuremath{\ge} 0 of energy i + 1/2, \ensuremath{\psi}(w) = \ensuremath{\Sigma}\textsubscript{i} (c\textsubscript{i} w\textsuperscript{i} + a\textsubscript{i} w\textsuperscript{\ensuremath{-}i\ensuremath{-}1}), \ensuremath{\psi}\textsubscript{j} = \ensuremath{\partial}\textsuperscript{(j)}\ensuremath{\psi} and Y\textsubscript{J} = :\ensuremath{\psi}\textsubscript{j\ensuremath{{}_1}} \ensuremath{\cdots} \ensuremath{\psi}\textsubscript{j\textsubscript{m}}: for a nonempty state J = \{j\ensuremath{{}_1} \textless{} \ensuremath{\cdots} \textless{} j\textsubscript{m}\}. In the proof of their Theorem 4.1, the piece T\ensuremath{{}_+} factors on the cut (I, \ensuremath{\alpha}) \textbar{} (J, \ensuremath{\beta}) through a wire r = (block, a, \ensuremath{\gamma}), where the block is (m, h(I), h(J)), a is the index of the multiplier monomial and \ensuremath{\gamma} is the intermediate state, of energy at most E + H + s; the right factor is \ensuremath{\langle}\ensuremath{\gamma} \textbar{} [w\textsuperscript{s\ensuremath{-}a}] Y\textsubscript{J} \textbar{} \ensuremath{\beta}\ensuremath{\rangle}. Take E = H and s = 0, so both wires have size about 2\textsuperscript{k} with k = log\ensuremath{{}_2} D(H), and \ensuremath{\gamma} has about \ensuremath{\surd}2 k bits. The \emph{plain mode split} puts one piece in one square: J at corner C, \ensuremath{\beta} at corner D, the occupations of \ensuremath{\gamma} on a set of modes C\ensuremath{'} as the labels of C's crossing bonds (bc, ac), the occupations on the complementary set D\ensuremath{'} as the labels of D's crossing bonds (da, bd), and \ensuremath{\Sigma}\textsubscript{cd} C \ensuremath{\cdot} D equal to the right factor. 

\emph{Claim.} For every split C\ensuremath{'} \ensuremath{\sqcup} D\ensuremath{'}, the bond cd has dimension at least \#J, so the plain mode split needs \ensuremath{\delta} \ensuremath{\ge} \ensuremath{\surd}2/6 \ensuremath{-} o(1) \ensuremath{\approx} 0.236 as H \ensuremath{\to} \ensuremath{\infty}. 

Proof. Restrict to the multiplier term a = 0 (coefficient 1), where the right factor is R(J, \ensuremath{\beta}, \ensuremath{\gamma}) = \ensuremath{\langle}\ensuremath{\gamma} \textbar{} [w\textsuperscript{0}] Y\textsubscript{J} \textbar{} \ensuremath{\beta}\ensuremath{\rangle}; block labels sit on both sides, so dim cd \ensuremath{\ge} rank M, with M the flattening of R across \{J, \ensuremath{\gamma}\textsubscript{C\ensuremath{'}}\} \textbar{} \{\ensuremath{\beta}, \ensuremath{\gamma}\textsubscript{D\ensuremath{'}}\}. 

(i) In [w\textsuperscript{0}], the creation terms of \ensuremath{\psi}\textsubscript{j} carry w\textsuperscript{i\ensuremath{-}j} with i \ensuremath{\ge} j and the annihilation terms w\textsuperscript{\ensuremath{-}i\ensuremath{-}1\ensuremath{-}j}; a term with t annihilators changes the particle number by m \ensuremath{-} 2t. For t = 0 every power must vanish, so each field creates exactly mode j\textsubscript{r}, with coefficient 1. The part of R with N(\ensuremath{\gamma}) = N(\ensuremath{\beta}) + \textbar{}J\textbar{} is therefore \ensuremath{\pm}[J \ensuremath{\cap} \ensuremath{\beta} = \ensuremath{\emptyset}, \ensuremath{\gamma} = J \ensuremath{\cup} \ensuremath{\beta}]. 

(ii) Give the row (J, \ensuremath{\gamma}\textsubscript{C\ensuremath{'}}) the grade N(\ensuremath{\gamma}\textsubscript{C\ensuremath{'}}) \ensuremath{-} \textbar{}J\textbar{} and the column (\ensuremath{\beta}, \ensuremath{\gamma}\textsubscript{D\ensuremath{'}}) the grade N(\ensuremath{\beta}) \ensuremath{-} N(\ensuremath{\gamma}\textsubscript{D\ensuremath{'}}). A nonzero entry has row grade minus column grade equal to \ensuremath{-}2t \ensuremath{\le} 0, so M is block upper triangular and its diagonal blocks carry exactly the signed union of (i). Hence rank M is at least the rank of the signed union. 

(iii) In the columns with \ensuremath{\beta} \ensuremath{\subset} C\ensuremath{'}, each row (J, \ensuremath{\gamma}\textsubscript{C\ensuremath{'}}) has at most one nonzero entry, at (\ensuremath{\gamma}\textsubscript{C\ensuremath{'}} \ensuremath{\setminus} J, J \ensuremath{\cap} D\ensuremath{'}). Rows with J \ensuremath{\subset} D\ensuremath{'} reach (N\textsubscript{D\ensuremath{'}}(H) \ensuremath{-} 1) \ensuremath{\cdot} N\textsubscript{C\ensuremath{'}}(H) distinct columns, and rows with J a single mode of C\ensuremath{'} reach every \ensuremath{\beta} \ensuremath{\subset} C\ensuremath{'} except at most one. So rank M \ensuremath{\ge} N\textsubscript{D\ensuremath{'}}(H) \ensuremath{\cdot} N\textsubscript{C\ensuremath{'}}(H) \ensuremath{-} 1 \ensuremath{\ge} N(H) \ensuremath{-} 1 = \#J, where N\textsubscript{S}(H) counts the subsets of S of energy at most H (every set splits into a C\ensuremath{'}-part and a D\ensuremath{'}-part). 

Then (\ensuremath{\theta} + \ensuremath{\delta})k \ensuremath{\ge} k, so \ensuremath{\theta} \ensuremath{\ge} 1 \ensuremath{-} \ensuremath{\delta}, and the four crossing bonds carry at most 2(1 \ensuremath{-} \ensuremath{\theta} + \ensuremath{\delta})k + 2\ensuremath{\delta}k \ensuremath{\le} 6\ensuremath{\delta}k, while the labels (\ensuremath{\gamma}\textsubscript{C\ensuremath{'}}, \ensuremath{\gamma}\textsubscript{D\ensuremath{'}}) take about 2\textsuperscript{\ensuremath{\surd}2 k} values. So \ensuremath{\delta} \ensuremath{\ge} \ensuremath{\surd}2/6 as k \ensuremath{\to} \ensuremath{\infty}. T\ensuremath{{}_-} is symmetric. \ensuremath{\blacksquare} 

\emph{Check.} Exact ranks modulo two primes near 2\textsuperscript{25}, with exact binomials, for H = E = 3 to 8 and five splits (lower half, upper half, even modes, odd modes, interleaved), with and without blocks: the top part equals the signed union, M is block triangular, and rank M \ensuremath{\ge} N\textsubscript{D\ensuremath{'}}N\textsubscript{C\ensuremath{'}} \ensuremath{-} 1 \ensuremath{\ge} \#J in every case (check\_splitrank.py, check\_splitrank\_blocked.py; rule fixed and hashed before the run of check\_splitrank.py; check\_splitrank\_blocked.py was added afterwards and is recorded as a deviation). 

\emph{Scope.} This closes the natural placement in which the intermediate state is carried literally, one piece per square: one fixed split of the modes, no mode copied to both corners, C's and D's crossing bonds carrying \ensuremath{\gamma}'s occupations (plus the block and multiplier labels, seen by both sides) and nothing else (so cd is the only channel between C and D), and the right factor represented exactly for all J and \ensuremath{\beta} of energy at most H = E. It does not cover routing J or \ensuremath{\beta} through A or B, splits that depend on the state, other encodings of \ensuremath{\gamma} (a change of basis on the wire), families whose member index is shared with the pieces, or other crossing identities (Pokutta, Pullagurla, Hsu; see the credits). So \ensuremath{\surd}2/8 \ensuremath{\approx} 0.177 remains only a cut count. 
\needspace{10\baselineskip}\subsection*{B12. Families below 1/5 (new in version 2.4)}

B11 says a family below 1/5 needs negative coefficients and squares leaning both ways. Here are such families. The identities are classical and the block-by-block use of them is Anthropic's (below); what we add is fitting their pieces into gln's thin squares, the families and the bounds, which we did not find in what we checked. 

\emph{B12.1. Signed-permutation identities.} Let A\textsubscript{0}, \dots{}, A\textsubscript{r\ensuremath{-}1} be n \ensuremath{\times} s matrices with entries 0, \ensuremath{\pm}1 and exactly one nonzero entry in each column, satisfying the Hurwitz--Radon conditions A\textsubscript{x}\textsuperscript{\ensuremath{\top}}A\textsubscript{v} + A\textsubscript{v}\textsuperscript{\ensuremath{\top}}A\textsubscript{x} = 2[x = v]\ensuremath{\cdot}I. Put \ensuremath{\psi}\textsubscript{k}(x, y) = (A\textsubscript{x})\textsubscript{k,y} and, for x\ensuremath{{}_0}, x\ensuremath{{}_2} \ensuremath{\in} [r] and x\ensuremath{{}_1}, x\ensuremath{{}_3} \ensuremath{\in} [s], P = \ensuremath{\Sigma}\textsubscript{k} \ensuremath{\psi}\textsubscript{k}(x\ensuremath{{}_0}, x\ensuremath{{}_3}) \ensuremath{\psi}\textsubscript{k}(x\ensuremath{{}_2}, x\ensuremath{{}_1}), Q = \ensuremath{\Sigma}\textsubscript{k} \ensuremath{\psi}\textsubscript{k}(x\ensuremath{{}_0}, x\ensuremath{{}_1}) \ensuremath{\psi}\textsubscript{k}(x\ensuremath{{}_2}, x\ensuremath{{}_3}). Then Q = (A\textsubscript{x\ensuremath{{}_0}}\textsuperscript{\ensuremath{\top}}A\textsubscript{x\ensuremath{{}_2}})\textsubscript{x\ensuremath{{}_1}x\ensuremath{{}_3}} and P = (A\textsubscript{x\ensuremath{{}_2}}\textsuperscript{\ensuremath{\top}}A\textsubscript{x\ensuremath{{}_0}})\textsubscript{x\ensuremath{{}_1}x\ensuremath{{}_3}}, so P + Q = 2X is exactly the Hurwitz--Radon relation, and C22 below is the case N = 8 of the same construction; neither identity is new. Q has rank at most n across the cut \{x\ensuremath{{}_0}x\ensuremath{{}_1} \textbar{} x\ensuremath{{}_2}x\ensuremath{{}_3}\} and P across \{x\ensuremath{{}_0}x\ensuremath{{}_3} \textbar{} x\ensuremath{{}_1}x\ensuremath{{}_2}\}. This is equation (71)/(74) of Anthropic's paper \emph{A 2\textsuperscript{o(n)} time algorithm for 3-SAT} (github.com/anthropics/formal-math, eth/paper.pdf), written there for r = s; the paper uses the eight-square case block by block, with a choice of piece in each block (its Definition 5 and Lemma 2), and counts only square blocks with N = 2, 4, 8. The link between the crossing and sums of squares is due to Hrube\v{s}, Wigderson and Yehudayoff (Proposition 4.1 of their paper on non-commutative circuits and the sum-of-squares problem). 

\emph{B12.2. One piece, one square.} P is the value of the square with A(x\ensuremath{{}_0}, da = y, ab = k) = \ensuremath{\psi}\textsubscript{k}(x\ensuremath{{}_0}, y), B(x\ensuremath{{}_1}, ab = k, bc = x) = \ensuremath{\psi}\textsubscript{k}(x, x\ensuremath{{}_1}), C(x\ensuremath{{}_2}, bc = x) = [x = x\ensuremath{{}_2}], D(x\ensuremath{{}_3}, da = y) = [y = x\ensuremath{{}_3}]: bonds n on ab, s on da, r on bc, 1 elsewhere. Moving the index to cd gives bonds n on cd, r on da, s on bc. Q is the same with the index on bc (r on ab, s on cd) or on da (s on ab, r on cd). Corners with entries \ensuremath{\pm}1 become Boolean by a parity chain: D sends its sign bit to A on da, A sends the XOR of its own sign bit and D's on ab, C sends its sign bit on bc, and B accepts the labels whose total parity is \ensuremath{\pi}. The signed square equals F\textsubscript{\ensuremath{\pi}=0} \ensuremath{-} F\textsubscript{\ensuremath{\pi}=1}, at the cost of one bit on each of da, ab and bc. 

\emph{B12.3. From blocks to families.} Corner-wise Kronecker products of squares are squares (bonds multiply), their values multiply, and X on k bits is the product of X on the blocks of a partition of the bits of x\ensuremath{{}_0} and of x\ensuremath{{}_1}. Take some piece blocks, some sliced bits of x\ensuremath{{}_0} or x\ensuremath{{}_1} (the member fixes their value, as in the slicing family of B10) and route the remaining bits along the diagonal or the side paths. Expanding \ensuremath{\Pi}(P + Q) over the m piece blocks gives 2\textsuperscript{m}X as a sum of signed squares, one for each choice of P or Q per block. The members are these squares for each choice, each slice value and each value of one global parity bit (paid once, on ab, bc and da), with coefficients \ensuremath{\pm}2\textsuperscript{\ensuremath{-}m} (slices multiply the number of members, not the denominator); each member picks its own lean \ensuremath{\theta}. There are 2\textsuperscript{m + (sliced bits) + 1} members. \ensuremath{\delta}* is the infimum over families at some size k (point 6); families at all large k, as in gln's \texttt{CrossingBuilt}, follow by B10's tensor powers and restriction at an arbitrarily small extra cost in \ensuremath{\delta}. 

\emph{B12.4. Eight squares: below 1/5.} r = s = n = 8 with the octonion matrices (Degen 1818, Graves 1843; \ensuremath{\sigma} and \ensuremath{\psi} as in equations (27)--(31) of Anthropic's paper). Per block of 3 + 3 bits, a piece costs 9 bond bits against 12 for routing, plus 1 bit of index. At k = 33t: 6t piece blocks and 5t routed blocks; each diagonal pair sends 6t + 1 bits along its diagonal and the rest along the side paths (each side-routed bit uses one bond of \{ab, cd\} and one of \{bc, da\}). \ensuremath{\delta}k = 6t + 1. All-P members lean \ensuremath{\theta} \ensuremath{\approx} 4/11, all-Q members \ensuremath{\theta} \ensuremath{\approx} 7/11. At k = 66 (t = 2; t = 1 gives 7/33 \textgreater{} 1/5) this is a family of 2\textsuperscript{13} thin squares at \ensuremath{\delta} = 13/66 \ensuremath{\approx} 0.197 \textless{} 1/5. The count is 2 \ensuremath{-} b \ensuremath{\le} 8\ensuremath{\delta} with \ensuremath{\delta} = b/3 for a fraction b of piece blocks, so b = 6/11 and \ensuremath{\delta} = 2/11; the bookkeeping was checked for t = 2, \dots{}, 8, and the bound \ensuremath{\delta}* \ensuremath{\le} 2/11 for the infimum follows from B12.5, which supersedes this family. 

\emph{B12.5. Hurwitz--Radon blocks: \ensuremath{\delta}* \ensuremath{\le} 8/47.} Take r = 16, s = n = 128 (\ensuremath{\rho}(128) = 16; Hurwitz 1923, Radon 1922). On \ensuremath{\mathbb{R}}\textsuperscript{1}\textsuperscript{6} let S\textsubscript{x} = L\textsubscript{x} \ensuremath{\otimes} Z (x = 1, \dots{}, 7) and S\textsubscript{8} = I\ensuremath{{}_8} \ensuremath{\otimes} J, with L\textsubscript{x} the octonion matrices, Z = diag(1, \ensuremath{-}1), J = [[0, \ensuremath{-}1], [1, 0]]. These are antisymmetric and pairwise anticommuting, and T = I\ensuremath{{}_8} \ensuremath{\otimes} [[0, 1], [1, 0]] is symmetric, orthogonal and anticommutes with each of them. Then A\textsubscript{0} = I, A\textsubscript{i} = S\textsubscript{i} \ensuremath{\otimes} I\ensuremath{{}_8} (i \ensuremath{\le} 8) and A\textsubscript{8+x} = T \ensuremath{\otimes} L\textsubscript{x} (x \ensuremath{\le} 7) are signed permutations satisfying B12.1. One block covers 4 bits of x\ensuremath{{}_0} and 7 of x\ensuremath{{}_1} (or the transpose, \ensuremath{\psi}\ensuremath{'}\textsubscript{k}(x, y) = \ensuremath{\psi}\textsubscript{k}(y, x)). A piece costs 18 bond bits against 22 for routing: it saves 4 bits per index bit, where the octonions save 3. 

At k = 94t take 7t blocks of each orientation, slice t bits of x\ensuremath{{}_0} and t of x\ensuremath{{}_1}, and send the remaining 16t bits of each diagonal pair along its diagonal; nothing goes on the side paths. The member index has 14t + 2t + 1 bits, and the members are thin at \ensuremath{\delta}k = 16t + 1 + e once the index placements balance the sides to within the slack e. With loads ab, bc, cd, da (parity bits included), a member fits iff max(ab, cd) + max(bc, da) \ensuremath{\le} k + 2\ensuremath{\delta}k. The sides carry 18 bits per block, 252t in all, so the condition reads \textbar{}E\ensuremath{{}_1} + 1\textbar{} + \textbar{}E\ensuremath{{}_2}\textbar{} \ensuremath{\le} 1 + 4e, where E\ensuremath{{}_1} and E\ensuremath{{}_2} are the imbalances ab \ensuremath{-} cd and bc \ensuremath{-} da before the parity bits. For a member with j\ensuremath{{}_1} and j\ensuremath{{}_2} P-blocks of the two orientations, put the index of half of each of the four groups (P and Q blocks of each orientation, rounded down or up) on each of the two bonds it may use. Writing each count as half its total plus a rounding r \ensuremath{\in} \{0, \ensuremath{\pm}\ensuremath{\tfrac12}\}, one finds E\ensuremath{{}_1} = 14(r\textsubscript{1} + r\textsubscript{2}) + 6(r\textsubscript{4} \ensuremath{-} r\textsubscript{3}) and E\ensuremath{{}_2} = 6(r\textsubscript{2} \ensuremath{-} r\textsubscript{1}) + 14(r\textsubscript{3} + r\textsubscript{4}), where r\textsubscript{1}, r\textsubscript{2} round the P counts and r\textsubscript{3}, r\textsubscript{4} the Q counts. So the slack depends only on the parities of t, j\ensuremath{{}_1} and j\ensuremath{{}_2}, and checking the eight cases gives e \ensuremath{\le} 2 for even t and e \ensuremath{\le} 3 for odd t. Hence \ensuremath{\delta}\textsubscript{t} \ensuremath{\le} (16t + 3)/(94t) for even t and (16t + 4)/(94t) for odd t, below 2/11 at every k = 94t with t \ensuremath{\ge} 4, and \ensuremath{\delta}* \ensuremath{\le} 8/47 \ensuremath{\approx} 0.1702. This is a bound on the infimum; no family is claimed at \ensuremath{\delta} = 8/47 itself. (This form of the rounding argument is the first reviewer's; we checked it for every member type up to t = 40.) An exhaustive search over placements gives the least slack e\textsubscript{t} = 3, 2, 3, 2, 3, 2, 3, 2 for t = 1, \dots{}, 8 (the second reviewer: up to t = 12), so the rounding bound is the least possible in this recipe there: \ensuremath{\delta} = 67/376 \ensuremath{\approx} 0.178 at k = 376, a family of 2\textsuperscript{129} thin squares at \ensuremath{\delta} = 131/752 \ensuremath{\approx} 0.174 at k = 752, and \ensuremath{\delta} = 195/1128 \ensuremath{\approx} 0.173 at k = 1128; \ensuremath{\delta}\textsubscript{t} decreases towards 8/47 along even t. These sizes belong to this recipe, with the parity bits on da, ab and bc and whole bits: moving the parity chain to bd, ac and bc (D to B, A to C, C to B) gives \ensuremath{\delta} = 17/94 \ensuremath{\approx} 0.181 \textless{} 2/11 already at k = 188. 

\emph{Where this stops.} A piece saves m \ensuremath{-} log\ensuremath{{}_2}n bond bits per index bit, where m is the number of input bits of the block. The count of B12.4 with this saving gives 2/(8 + m \ensuremath{-} log\ensuremath{{}_2}n), but only while at least \ensuremath{\delta}k bits of each diagonal pair are left to route; the Hurwitz--Radon block covers so many bits that the diagonals, not the sides, bind, hence 8/47 rather than 1/6. A linear program over all Hurwitz--Radon shapes [2\textsuperscript{a}, 2\textsuperscript{b}, 2\textsuperscript{b}] and their stacked forms up to 2\textsuperscript{16} finds nothing better than [16, 128, 128]. This is exploratory and no claim. A signed-permutation formula [32, 32, 64] would give 1/6 by the same count; we do not know whether one exists. The values are not claimed optimal: Hrube\v{s}'s constructions and Anthropic's graded operators are untried. All bounds here are for the exact span. The pieces used here are those of finite identities. B11.3, which concerns the asymptotic crossing identity in the mode basis, does not apply to them, and the members lean both ways as B11.2 requires. 

\emph{Check.} Rules fixed and hashed before each run (RULE\_addendum\_22\_octonion.md, RULE\_addendum\_23\_hurwitz\_radon.md). check\_octonion\_family.py checks exactly the identity, the four piece squares and their Boolean parity splits, 54 routing patterns, two complete families at N = 64 against X on all 64\textsuperscript{4} entries, and the bookkeeping for t = 2, \dots{}, 8. check\_hurwitz\_radon\_family.py checks the 256 Hurwitz--Radon relations, the identity on all 16\ensuremath{\cdot}128\ensuremath{\cdot}16\ensuremath{\cdot}128 entries for both orientations, the eight piece squares and their parity splits, the Kronecker and sign lemmas on random squares, and the exhaustive bookkeeping for t = 1, \dots{}, 8. Two fresh-session reviewers, with a written brief and no chat history (Claude Opus 5.5 and Claude Opus 5), redid the checks with their own code and found both claims hold. The first used its own Hurwitz--Radon matrices, the pieces in the corner order of Defs.lean, complete families against X at N = 32, 64 and 128 (including real [16, 128, 128] blocks with slices), and the exhaustive bookkeeping at k = 66, 376 and 752; the second used its own matrices and exact contraction by the formula of Defs.lean, complete families at N = 64, and integer programs over every member type (C22 to t = 14, C23 to t = 12). 
\needspace{10\baselineskip}\subsection*{Data}

Rules, results and scripts: folders 46\_ to 50\_ and 54\_ (version 2.2 adds addenda 9 to 17 of folder 49\_, the scripts check\_scales.py, check\_quantum\_cuts.py, check\_fracture\_upper.py, check\_floor.py, check\_smalln.py, check\_windows.py, check\_slicing.py and check\_slicing\_isquare.py, and the literature check GATE4\_B10.md; version 2.3 adds addenda 18 to 21 of folder 49\_, the rule RULE\_addendum\_21\_splitrank.md, the scripts check\_splitrank.py and check\_splitrank\_blocked.py, and, for the record, check\_modesplit\_budget.py and check\_merge\_bound.py, whose estimates B11 supersedes; version 2.4 adds addenda 22 and 23 of folder 49\_, the rules RULE\_addendum\_22\_octonion.md and RULE\_addendum\_23\_hurwitz\_radon.md, the scripts check\_octonion\_family.py and check\_hurwitz\_radon\_family.py with their outputs, check\_rounding\_proof.py for the rounding argument of B12.5, and the review brief BRIEF\_review\_C22\_C23.md) in the data bundle (rules fixed and hashed before each check). 
\end{document}